\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,microtype,array}
\usepackage[letterpaper,textwidth=384pt,textheight=621pt,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194969}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\rd}{\operatorname{rd}}

\title[The critical order of coincidence moments]{The critical order of
coincidence moments\\ for separation cutoff}
\author{Feiyan (Luka) Luo}
\address{Independent researcher, Luxembourg}
\date{30 December 2026}

\begin{document}
\begin{abstract}
For chains on $N$ states let $R_N=(N\log^2(2N))^{1/3}$. We determine
how many coincidence moments, the probabilities that several
independent copies of a chain started at one state are found
together, are needed to fix its separation cutoff. If two symmetric
half-lazy chains have equal row power sums of all orders up to
$r\ge cR_N$ at every start and time, then their separation curves
agree, up to an arbitrarily small error, after a shift of order the
relaxation time, so separation
cutoff transfers from one to the other with no assumption on total
variation. Conversely, for every $r=o(R_N)$ there are families of
chains that agree in all mixed coincidence moments up to order $r$,
in all return probabilities, and exactly at every time in the
worst-start total variation, relative entropy and $L^p$ distances,
which all have total variation cutoff at a common time $a$, and
whose limiting separation profile on $(a,2a)$ is an arbitrary
nonincreasing function. The underlying estimate is that equal power
sums up to order $r$ of two probability vectors on $N$ points force
their smallest entries to differ by at most $C\log^2(2N)/r^3$, which
is sharp including the logarithm. We also treat inexact moments,
for which the critical precision is
$\exp[-\Theta(N^{1/3}\log^{5/3}N)]$, total variation, for which order
$N^{1/3}$ suffices, and non-uniform stationary laws. The transfer
theorem, the threshold theorem and the upper bound in the endpoint
estimate are formalized in Lean~4 with Mathlib.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

\subsection{The question}
A sequence of finite Markov chains exhibits \emph{cutoff} when its
distance from stationarity drops from near its maximum to near zero
in a time window that is short compared with the mixing time. Since
the work of Aldous and Diaconis \cite{AD86,AD87}, a central problem
has been to find verifiable conditions for cutoff. The condition
that the mixing time be much larger than the relaxation time, known
as the product condition, is necessary for cutoff in total variation
for reversible chains \cite[Proposition~18.4]{LPW} and was
conjectured by Peres in 2004 to be sufficient for many natural
classes of chains; see \cite[Section~1]{BHP} and \cite{DSC}. It is
not sufficient in general \cite[Example~18.7 and Notes to
Chapter~18]{LPW}. Positive results include the equivalence for
birth-and-death chains \cite{DSC,DLP}, the $L^p$ theory of Chen and
Saloff-Coste \cite{CSC}, the characterization by concentration of
hitting times of Basu, Hermon and Peres \cite{BHP}, and the entropic
criterion of Salez \cite{Salez}. All of these are statements about
one sequence of chains.

This paper asks a comparative question. \emph{Suppose that two
chains on the same state space share a prescribed body of data.
Must they have the same cutoff behaviour?} Results on sensitivity of
mixing times \cite{DP,HP} show that cutoff can be created or
destroyed by perturbations of the transition probabilities that are
small in a multiplicative sense. Here the chains are constrained
instead through an explicit family of observables, and the size of
that family is the parameter.

The observables are \emph{coincidence moments}. For a symmetric
transition matrix $P$ on $N$ states, a start $x$ and times
$t_1,\ldots,t_j$, let
\[
    M_x(P;t_1,\ldots,t_j)=\sum_y\prod_{i=1}^jP^{t_i}(x,y)
\]
be the probability that $j$ independent copies of the chain started
at $x$, observed at the times $t_1,\ldots,t_j$, are all at the same
state. With equal times these are the power sums of the row
$P^t(x,\cdot)$. They are the statistics available to an observer who
can tell whether two samples coincide but cannot otherwise read the
state. Collision counts of this kind are the basis of the classical
tests for uniformity and for closeness of distributions, and of
tests for mixing and expansion built on them
\cite{Paninski,BFRSW,GR}. The order $j=2$ at a single time is the
return probability $P^{2t}(x,x)$, so order two at all times already
fixes the spectrum.

We work with separation distance
$s_P(t)=1-N\min_{x,y}P^t(x,y)$, which is governed by the smallest
entry of $P^t$. This is the distance for which coincidence moments
are least informative at low order, because a low-degree power sum
of a probability vector is insensitive to its smallest entries. The
question is therefore one of degree: how large must the order be
before the power sums of a row detect its minimum at the scale $1/N$?

\subsection{Main results}
Let a \emph{chain} be an irreducible symmetric stochastic matrix with
all diagonal entries at least $1/2$, and put
\[
            R_N=(N\log^2(2N))^{1/3}.
\]
Precise definitions are in Section~\ref{sec:setting}. Our results
identify $R_N$ as the critical order.

\begin{maintheorem}[Endpoint estimate]\label{main:A}
If probability vectors $p,q$ on $N$ points have equal power sums
$\sum_ip_i^j=\sum_iq_i^j$ for $1\le j\le r$, then
\[
     N\,|\min\nolimits_ip_i-\min\nolimits_iq_i|\le
        \min\Bigl\{1,\ \frac{CN\log^2(2N)}{r^3}\Bigr\}
\]
for an absolute constant $C$. Conversely, for all large $N$ and all
$1\le r\le N/8$ there are chains $P,Q$ on $N$ states that match all
mixed coincidence moments through order $r$ and satisfy
$|s_P(1)-s_Q(1)|\ge c\min\{1,N\log^2(2N)/r^3\}$.
\end{maintheorem}

\begin{maintheorem}[Transfer of cutoff at the critical order]\label{main:B}
Fix $c_0>0$ and $\eta>0$. If two chains on $N$ states have equal row
power sums of every order up to $r\ge c_0R_N$, at every start and
every time, then for all sufficiently large $N$ and all $t$
\[
  s_P(t+\lceil C\tau\rceil)\le s_Q(t)+\eta,\qquad
  s_Q(t+\lceil C\tau\rceil)\le s_P(t)+\eta ,
\]
where $\tau$ is their common relaxation time and $C=C(c_0,\eta)$.
Consequently, if one of two such sequences has separation cutoff,
then so does the other, at the same location. No assumption is made
on total variation.
\end{maintheorem}

\begin{maintheorem}[Arbitrary profiles below the critical order]\label{main:C}
Let $r_N\ge1$ be integers. The condition $r_N=o(R_N)$ is necessary and
sufficient for the existence, at every large $N$, of a family of
chains on $N$ states with the following properties. Any two members
match all mixed coincidence moments through order $r_N$, from every
start and for all lists of times. They have the same worst-start
total variation, relative entropy and $L^p$ distances, for every
$1\le p\le\infty$, at every time. They produce identical laws for a
common deterministic report whose conditional entropy tends to zero.
All members have total variation cutoff at a common time $a_N$. And
for every nonincreasing $\phi:(1,2)\to[0,1]$ some sequence of
members has separation distance converging to $\phi(c)$ at time
$\lfloor ca_N\rfloor$ for every $1<c<2$.
\end{maintheorem}

For reversible chains $s(2t)\le1-(1-\bar d(t))^2$
\cite[Lemma~6.17]{LPW}, where $\bar d(t)$ is the largest total
variation distance between two rows of $P^t$, so total variation cutoff at $a_N$ forces
separation to be near one before $a_N$ and near zero after $2a_N$.
Theorem~\ref{main:C} says that below order $R_N$ these are the only
constraints, even when every other standard worst-start distance is
fixed exactly. Theorems~\ref{main:B} and~\ref{main:C} are stated
with proofs as Theorems~\ref{th:critshift} and~\ref{th:gates}, and
Theorem~\ref{main:A} as Theorems~\ref{th:raw-minimum}
and~\ref{th:raw-sharp}. Together they give two thresholds
(Corollary~\ref{cor:trichotomy}): arbitrary profiles are possible
exactly when $r_N/R_N\to0$, and matching moments through order $r_N$
always synchronizes separation cutoff exactly when
$\liminf r_N/R_N>0$. The construction uses the stronger mixed
moments and the transfer theorem only the weaker row moments, so the
answers are the same for both kinds of data.

We prove three further results.
\begin{itemize}
\item \emph{Total variation.} Equal power sums through order $r$
force the total variation distances from uniform of two probability
vectors to differ by at most $C\sqrt{N/r^3}$
(Theorem~\ref{th:raw-tv}). Thus order $N^{1/3}$, without the
logarithm, suffices to synchronize total variation cutoff.
\item \emph{Inexact data.} If every mixed coincidence moment is
known only up to an additive error $\epsilon_N$, the three natural
criteria hold with $r_N$ replaced by the effective order
$\min\{r_N,\log(1/\epsilon_N)/\log(2N)\}$
(Theorem~\ref{thm:abs}). With all orders available, the critical
precision is $\exp[-\Theta(N^{1/3}\log^{5/3}N)]$.
\item \emph{Non-uniform stationary laws.} For reversible half-lazy
chains with smallest stationary mass $1/B$ the thresholds are the
same with $R_N$ replaced by $(B\log^2(2B))^{1/3}$, for moments of the
density with respect to the stationary law
(Theorem~\ref{th:weighted}).
\end{itemize}

\subsection{Relation to earlier work}

\paragraph{Total variation and separation cutoff}
Separation distance was introduced in \cite{AD86,AD87}. It dominates
total variation, and for reversible chains the two mixing times
differ by at most a factor two up to the choice of thresholds
\cite[Lemmas~6.16 and~6.17]{LPW}. For birth-and-death chains
separation cutoff and total variation cutoff are equivalent
\cite{DSC,DLP}. Whether they are equivalent in general was asked in
\cite[Question~5.1]{DLP}; see also \cite[Chapter~26]{LPW}. Hermon,
Lacoin and Peres \cite{HLP} showed that neither
implies the other, even for lazy simple random walks on graphs of
bounded degree, and gave examples in which both cutoffs occur at
times in ratio two. More recently, Teyssier \cite{Teyssier25} showed
that every continuous total variation cutoff profile occurs, and the preprint
\cite{Hex06990} prescribes total variation and separation window
profiles simultaneously on Cayley graphs of elementary abelian
$2$-groups. Limit profiles for specific chains are studied in
\cite{Teyssier20,NOT}.

In those examples the chains being contrasted, or a chain and the
profile being prescribed, are not constrained to share any data
beyond the spectrum. Theorem~\ref{main:C} strengthens the direction
``total variation cutoff does not imply separation cutoff'' of
\cite{HLP} in this respect: the chains may agree in all coincidence
moments up to any order $o(R_N)$, in all return probabilities, in a
report that hides a vanishing amount of information and, exactly
and at every time, in every worst-start distance other than
separation, and still the separation profile is free on the whole
interval allowed by \cite[Lemma~6.17]{LPW}.
Theorem~\ref{main:B} shows that this freedom ends at order $R_N$.
We are not aware of an earlier formulation of the question of which
moment data determine separation cutoff, and we did not find one in
the literature searched for this paper.

\paragraph{The largest root from power sums}
Theorem~\ref{main:A} is the analogue for the smallest entry of a
probability vector of a problem studied by Anari, Oveis Gharan,
Saberi and Srivastava \cite{AOSS}: how well do the first $k$ power
sums of $n$ nonnegative numbers determine the largest one? They
prove that for $k>\log n$ the largest element is determined up to a
factor $1+O((\log n)/k)^2$ \cite[Theorem~3.1]{AOSS}, and that a
factor $1+\Omega((\log(2n/k))/k)^2$ cannot be avoided
\cite[Theorem~3.2]{AOSS}. Applying their upper bound to the numbers
$M-p_i$, where $M$ is the largest entry of the two vectors, gives
\[
    N\,|\min\nolimits_ip_i-\min\nolimits_iq_i|
            \le \frac{C\,NM\log^2N}{r^2}.
\]
This is at least as strong as Theorem~\ref{main:A} when $M\le1/r$,
and in particular for vectors of bounded density. The new point in
Theorem~\ref{main:A} is the uniform bound: entries larger than $8/r$
are few, because the total mass is one, and can be deleted by a
polynomial factor of low degree before a Chebyshev polynomial is
applied. This gains a factor $1/(rM)$. It is the uniform bound that
is needed for chains, since near the separation cutoff time a row
can still carry most of its mass on few states. The proof of
Theorem~\ref{main:B} needs a further relative version
(Proposition~\ref{pr:raw-relative}).

For sharpness we need lists whose length exceeds the number of
matched power sums only slightly, in order to keep the number of
states of a realizing chain under control. In that range the lower
bound of \cite[Theorem~3.2]{AOSS} loses its logarithm.
Lemma~\ref{lem:raw-end} constructs two lists of length
$r+O(\sqrt r)$ with equal power sums through order $r$ and largest
elements in ratio $1+\log^2(r)/(256r^2)$, by moving one element
and compensating with a Lagrange interpolation flow on the others.
At the other extreme, lists of length $r+1$ admit no logarithm: the
exact extremal ratio is determined in the preprint \cite{Hex02971}.
The case of a fixed number of power sums is treated in the recent
preprint \cite{Ahmed}.

The use of Chebyshev polynomials as test functions for moment
constraints is classical \cite{KN}. In statistics the same duality
between matched moments and polynomial approximation underlies the
optimal estimation of the support size of a distribution
\cite{WY}, and moment matching bounds for the recovery of a spectrum
from samples \cite{KV}. Our Theorem~\ref{th:raw-tv} is of this type,
for the distance to uniformity.

\paragraph{Testing and estimation}
The literature on estimating mixing parameters from data studies how
many samples are needed \cite{BFRSW,HKLPSW}, and how hard the
problem is computationally \cite{BBM}. Our results are of a
different kind. The data are exact, or exact up to a deterministic
error in Theorem~\ref{thm:abs}, and we ask what they determine.
We do not study sample complexity.

\subsection{Ideas of the proofs}
For the endpoint estimate, let $\alpha<\beta$ be the two minima and
apply to both vectors the nonnegative polynomial
$A(x)^2\,T_k(1+2(\beta-x)/(u-\beta))^2$, where $A$ vanishes at all
entries larger than $u=8/r$ and $T_k$ is a Chebyshev polynomial of
degree $k\approx r/4$. On the vector with minimum $\beta$ the test
is bounded by one at every entry, while at $\alpha$ it is
exponentially large in $k\sqrt{(\beta-\alpha)/u}$. Equality of the
power sums bounds its value at $\alpha$ by $N$.

At the critical order this argument leaves a discrepancy of
constant size at a single time, and such a discrepancy can occur
(Theorem~\ref{th:raw-sharp}). The transfer theorem uses time. A
persistent gap between the minima of two paired rows forces, by the
same polynomial test, a fixed proportion of the mass of one row to
sit on entries of size between $\delta/r$ and $32/r$. The spectral
gap destroys such a configuration within a bounded number of
relaxation times, and the minimum of a row is monotone in time.

The construction for Theorem~\ref{main:C} starts from a list of
labels on the unit circle whose polynomial sums up to degree $2r$
are invariant under the antipodal map although the list itself is
not (Lemma~\ref{lem:raw-four}). Its asymmetry is of size
$\delta\asymp\log^2(2r)/r^2$, which is best possible for lists of
length polynomial in $r$. The chains
consist of many binary trees carrying these labels, a large region
in which the walk is refreshed, and one additional state. Pairs of
families of trees are joined in two ways: by weak direct links, whose
weights encode a prescribed profile, and by long private paths
attached to every vertex, whose entrance weights depend on the
label. The models differ only in how the ends of the paths are
matched. This difference is invisible to all polynomial statistics
of degree at most $r$ in the label, hence to all mixed moments of
order $r$. It is visible only between labels at the extreme point of the
list, where the route through the paths is blocked in one model,
and there the
separation distance is governed by the weak links alone. The length
of the paths is what brings the admissible order up to the cube
root scale; Section~\ref{sec:raw-barrier} shows that designs with a
single table of links with bounded entries stop near the fourth
root of $N$. The
additional state and one unlabelled tree serve to make the
worst-start total variation, entropy and $L^p$ curves literally
equal.

\subsection{Formal verification and the use of AI}
The statements of Theorems~\ref{main:B} and~\ref{main:C}, the upper
bound of Theorem~\ref{main:A}, the criteria for inexact data and the
threshold for non-uniform stationary laws have been formalized and
proved in Lean~4 with Mathlib. Section~\ref{sec:formal} lists
exactly what was formalized, what was not, and where the formal
proofs take a different route from the written ones. The sources
accompany this paper.

This work was produced with extensive use of artificial-intelligence
systems. A statement is given before the references. The paper has
not yet been reviewed by experts, and the search for prior work
reported above, carried out on 30 December 2026, was not exhaustive.

\subsection{Organization}
Section~\ref{sec:setting} fixes notation. Sections~\ref{sec:raw-minimum}
to~\ref{sec:raw-tv} contain the comparison theorems: the endpoint
estimate, the transfer theorem and the total variation bound.
Section~\ref{sec:raw-sharp} proves sharpness of the endpoint estimate
and builds the label lists. Section~\ref{sec:tools} collects the
facts about the tree walk used in Section~\ref{sec:gates}, which
proves Theorem~\ref{main:C}. Section~\ref{sec:two-meanings} derives
the two thresholds, and Section~\ref{sec:raw-barrier} explains why
the private paths are needed. Sections~\ref{sec:abs-main}
and~\ref{sec:weighted} treat inexact data and non-uniform stationary
laws. Section~\ref{sec:formal} describes the formalization, and
Section~\ref{sec:open} lists open problems.

\section{Setting and notation}
\label{sec:setting}

\subsection{Chains and distances}
Throughout, a \emph{chain} on $N$ states is an irreducible symmetric
stochastic matrix $P$ with $P(x,x)\ge1/2$ for every $x$; we call such
a matrix \emph{half-lazy}. Its stationary law $\pi$ is uniform, it is
reversible, and all its eigenvalues are nonnegative. Write
$1=\lambda_1>\lambda_2\ge\cdots\ge\lambda_N\ge0$ for the eigenvalues
and $\tau=1/(1-\lambda_2)$ for the relaxation time. Section~\ref{sec:weighted}
treats reversible half-lazy chains with a general stationary law.

For a start $x$ and an integer time $t\ge0$ we use the following
distances of the row $\mu=P^t(x,\cdot)$ from $\pi$:
\begin{align*}
 &\text{total variation} && \tfrac12\textstyle\sum_y|\mu(y)-1/N|,\\
 &\text{separation} && 1-N\min_y\mu(y),\\
 &\text{relative entropy} && \textstyle\sum_y\mu(y)\log(N\mu(y)),\\
 &\text{centred }L^p,\ 1\le p\le\infty && \|N\mu-1\|_{L^p(\pi)} .
\end{align*}
The corresponding \emph{worst-start} quantities are the maxima over
$x$. We write $d_P(t)$ for the worst total variation distance and
\[
            s_P(t)=1-N\min_{x,y}P^t(x,y)
\]
for the worst separation distance. One has $d_P\le s_P$, and both are
nonincreasing in $t$. We abbreviate total variation by TV and
relative entropy, the Kullback--Leibler divergence from $\pi$,
by KL.

Let $(P_k)$ be a sequence of chains on $N_k$ states and let $D_k(t)$
be one of the worst-start distances with values in $[0,1]$. The
sequence has \emph{cutoff at $t_k$} in this distance if
$t_k\to\infty$ and, for every fixed $0<\epsilon<1$,
\[
   D_k(\lfloor(1+\epsilon)t_k\rfloor)\longrightarrow0,\qquad
   D_k(\lfloor(1-\epsilon)t_k\rfloor)\longrightarrow1 .
\]
We write $\bar d_P(t)=\max_{x,y}\|P^t(x,\cdot)-P^t(y,\cdot)\|_{\rm TV}$;
it is submultiplicative and $d_P\le\bar d_P\le2d_P$
\cite[Section~4.4]{LPW}.
A \emph{separation profile} on $(1,2)$ relative to a scale $a_k$ is
the function $c\mapsto\lim_k s_{P_k}(\lfloor ca_k\rfloor)$, when
the limit exists for every $1<c<2$. It is nonincreasing.

\subsection{Coincidence moments}
Two chains $P,Q$ on the same set of $N$ states are compared start by
start. For a start $x$, an order $j\ge1$ and nonnegative integer
times $t_1,\ldots,t_j$ put
\begin{equation}\label{eq:mixed}
       M_x(P;t_1,\ldots,t_j)=
               \sum_y\prod_{i=1}^j P^{t_i}(x,y).
\end{equation}
This is the probability that $j$ independent copies of the chain,
all started at $x$ and observed at the respective times
$t_1,\ldots,t_j$, are found at one and the same state. We call these
numbers \emph{mixed coincidence moments}. When all the times equal
$t$ they are the power sums $\sum_y P^t(x,y)^j$ of the row
$P^t(x,\cdot)$, which we call \emph{row moments}.

We say that $P$ and $Q$ \emph{match mixed moments through order $r$}
if $M_x(P;\mathbf t)=M_x(Q;\mathbf t)$ for every $x$, every
$1\le j\le r$ and every list $\mathbf t=(t_1,\ldots,t_j)$, and that
they \emph{match row moments through order $r$} if this holds for the
lists with $t_1=\cdots=t_j$. Matching at a single time $t$ refers
to the lists $(t,\ldots,t)$ only. By expansion, either kind of
matching is equivalent to the corresponding statement with any or
all of the factors centred by $1/N$. The order $j=2$ at a single
time $t$ gives $M_x(P;t,t)=P^{2t}(x,x)$, so matching row moments of
order two at all times and starts forces equal return probabilities
at even times and hence equal spectra.

\subsection{The critical order}
For $N\ge1$ put
\[
                R_N=(N\log^2(2N))^{1/3}.
\]
For probability vectors $p,q$ on $N$ points we write
$\underline p=\min_ip_i$, and we say that $p$ and $q$ have equal
power sums through order $r$ if $\sum_ip_i^j=\sum_iq_i^j$ for
$1\le j\le r$. The letters $C,c$ denote positive absolute
constants whose values may change from line to line, and
$T_k$ is the Chebyshev polynomial of the first kind, for which
$T_k(1+v)=\cosh(k\operatorname{arcosh}(1+v))$ when $v\ge0$.

\subsection{Reports}
A \emph{deterministic report} is a map $f$ from the state space to a
set of symbols. Two chains have the same \emph{report laws} if, for
every start $x$ and every horizon, the sequence
$f(X_1),f(X_2),\ldots$ has the same law under both chains.
The \emph{stationary conditional entropy} of the report is
$H(X\mid f(X))$ for a uniform state $X$, in nats. It measures how
much of the state the report hides. A report that publishes the
state exactly has entropy zero and identifies the chain, so the
interest lies in reports whose entropy tends to zero.

\section{What equal power sums force at the lower endpoint}
\label{sec:raw-minimum}

Recall that \(\underline p=\min_i p_i\) for a probability vector
\(p\) on \(N\) points.

\begin{theorem}\label{th:raw-minimum}
If probability vectors \(p,q\) satisfy
\(\sum_i p_i^j=\sum_i q_i^j\) for \(1\le j\le r\), then
\[
            N|\underline p-\underline q|
                 \le \min\left\{1,\,
                        \frac{C N \log^2(2N)}{r^3}\right\}
\]
for an absolute constant \(C\).
For \(r\ge N\) the minima agree exactly.
\end{theorem}

\begin{proof}
Newton's identities give the complete multiset at
\(r\ge N\), so assume \(8\le r<N\); smaller orders
are covered by increasing \(C\). Write
\(\alpha=\underline p<\beta=\underline q\), interchanging
the two vectors as needed. Set \(u=8/r\) and take
\[
       A(x)=\prod_{z>u}\frac{z-x}{z-\alpha},
\]
including the entries of both vectors above \(u\).
There are at most \(2/u=r/4\) factors by the two unit
masses. On \([\alpha,u]\) their product lies in \([0,1]\).

Use the polynomial
\[
    B(x)=A(x)^2
       T_k\!\left(1+\frac{2(\beta-x)}{u-\beta}\right)^2,
         \qquad k=\lfloor r/4\rfloor,
\]
where \(T_k\) is the Chebyshev polynomial of the first
kind. Its degree is at most \(r\), and \(\beta\le1/N<u\).
Thus
\[
     B(\alpha)\le\sum_i B(p_i)=\sum_i B(q_i)\le N .
\]

The first inequality is positivity. The last follows
from \(A\)'s zeros and \(|T_k|\le1\) on \([-1,1]\).
At \(\alpha\) we have \(A(\alpha)=1\), and
\(T_k(1+v)=\cosh(k\operatorname{arcosh}(1+v))\).
For \(v=2(\beta-\alpha)/(u-\beta)\) we have
\(0<v\le 2/7\), and
\(\operatorname{arcosh}(1+v)\ge c_1\sqrt v
\ge c_2\sqrt{r(\beta-\alpha)}\).
Taking logarithms proves the bound.
\end{proof}

\begin{corollary}\label{cor:raw-upper}
Let \(P,Q\) be stochastic matrices on \(N\) states with uniform
stationary law. If they match row moments through order \(r\) at
a time \(t\), then
\[
       |s_P(t)-s_Q(t)|
                 \le C N\log^2(2N)/r^3 .
\]
If this holds at every time, then \(r/(N\log^2(2N))^{1/3}\to\infty\)
ensures identical limiting separation curves along sequences
of such pairs, including cutoff transfer at the same location whenever either
sequence has separation cutoff.
\end{corollary}
\begin{proof}
Take the minimum over starting rows in
Theorem~\ref{th:raw-minimum}, using
\(s_P(t)=1-N\min_{x,y}P^t(x,y)\). Uniformly vanishing
distance between the two curves permits the same
fixed relative shifts about a cutoff location.
\end{proof}

This argument does not require reversibility, agreement
of return probabilities, or homogeneity in time.
As explained in the introduction, the weaker bound with
\(N\log^2(2N)/r^3\) replaced by \(NM\log^2(N)/r^2\), where \(M\)
is the largest entry of the two vectors, follows from
\cite[Theorem~3.1]{AOSS}. The factor \(A\) in the proof above,
which removes the entries larger than \(8/r\), is what gives the
bound uniformly in \(M\).

\subsection{A relative comparison near the end of mixing}
\begin{proposition}\label{pr:raw-relative}
Let \(P,Q\) be as in Corollary~\ref{cor:raw-upper} and suppose that
they match row moments through order \(r\ge 8\log(2N)\) at a time
\(t\). Then
\[
       |s_P(t)-s_Q(t)|
          \le \frac{C N\log^2(2N)}{r^3}
                         \min\{s_P(t),s_Q(t)\}.
\]
In particular, if \(r=\Omega((N\log^2 N)^{1/3})\) and the matching
holds at every time, then vanishing separation on one side is
equivalent to vanishing separation on the other, along any
sequence of times. If both sequences have separation cutoff, their
locations are asymptotically equivalent.
\end{proposition}

\begin{proof}
Use \(\alpha=\underline p<\underline q=\beta\)
as before. If \(\beta=1/N\), both vectors are uniform
by the second moment. Otherwise set
\[
       u=\beta+8(1-N\beta)/r .
\]
Only include entries \(z>u\) of \(q\) in \(A\).
There are at most \(r/8\) of these since
\(\sum_i(q_i-\beta)=1-N\beta\). The same nonnegative
test gives
\[
 \cosh\!\left(k\operatorname{arcosh}
             \left(1+\frac{2(\beta-\alpha)}{u-\beta}\right)
                                      \right)\le\sqrt N.
\]
Indeed the entries of \(p\) other than its minimum
are used only for positivity. Inverting, using
\(k=\lfloor r/4\rfloor\) and boundedness of
\(\operatorname{arcosh}(\sqrt N)/k\), gives
\[
      \frac{\beta-\alpha}{u-\beta}
                 \le C \log^2(2N)/r^2 .
\]
This proves the relative comparison row by row and
then for worst separation by maximization. With a
bounded multiplier, a positive relative shift past
either cutoff therefore yields vanishing separation
for both chains. When both have cutoff apply this
in each direction.
\end{proof}

\section{Transfer of separation cutoff at the critical order}
\label{sec:thresholdshift}
The relative bound alone compares vanishing separations.
To compare the opposite end of cutoff as well, use a
single starting row over an interval of times. A persistent
discrepancy would force a positive fraction of that row
to stay at the same probability scale. Spectral smoothing
precludes this.

\begin{theorem}\label{th:critshift}
Fix $c_0>0$. Let two chains on $N$ states match row moments through
order $r\ge c_0 R_N$, at every integer time and every
start. For each $\eta>0$
there is a constant $C=C(c_0,\eta)$ such that, for all
sufficiently large $N$ and all $t$,
\begin{equation}\label{eq:shift-crit}
 s_P(t+\lceil C\tau\rceil)\le s_Q(t)+\eta,\qquad
 s_Q(t+\lceil C\tau\rceil)\le s_P(t)+\eta ,
\end{equation}
where $\tau$ is the common relaxation time. In particular
separation cutoff transfers at the same asymptotic location
without any assumption on the TV curves.
\end{theorem}

\begin{proof}
The second moments summed over all starts give the traces
of all even powers. By nonnegativity of the spectra the
two chains have the same spectrum. Reduce $r$, if necessary,
to $\lceil c_0 R_N\rceil$. Thus $r=o(N)$.

\emph{1. A gap forces mass at a specified scale.}
Consider two probability vectors $p,q$ with equal power
sums through $r$ and
$\alpha=\min p<\min q=\beta$,
$N(\beta-\alpha)>\eta$. For sufficiently small fixed
$\delta>0$ depending only on $c_0,\eta$, we claim
\[
          \sum_{i:\ \delta/r<q_i\le32/r}q_i
                            \ \ge\ b:=\delta/16.
\]
If there were at most $r/8$ entries of $q$ above
$u=\delta/r$, use the polynomial of
Proposition~\ref{pr:raw-relative} with these entries
alone deleted. Here $u>1/N$ for large $N$.
The resulting hyperbolic cosine estimate gives
\[
  N(\beta-\alpha)\le
            C_1N(u-\beta)\frac{\log^2(2N)}{r^2}
       \le C_1\delta/c_0^3 .
\]
Choosing $\delta$ sufficiently small contradicts the gap.
More than $r/8$ entries must therefore exceed $\delta/r$,
and at most $r/32$ exceed $32/r$. This proves the claim.

\emph{2. Such mass cannot persist.}
Fix any start $x$ of $Q$ and set $q_j=Q^j(x,\cdot)$.
Write $A_j$ for its mass on entries above $\delta/r$
and $B_j$ for its mass on entries above $32/r$.
For $v=\lceil C_2\tau\rceil$,
\[
    A_{j+v}\le B_j+\frac r{\delta N}
                        + e^{-C_2}\sqrt{32/\delta}.
\]
Indeed the part above $32/r$ contributes at most $B_j$.
The other subprobability has centred counting $\ell^2$
norm at most $\sqrt{32/r}$. Its new mass on any set of
size at most $r/\delta$ is bounded by the remaining two
terms by Cauchy--Schwarz and the spectral gap.
Choose $C_2$ large and then $N$ large so the error is at
most $b/2$. Whenever the band in Part 1 carries mass at
least $b$, we have $A_{j+v}\le A_j-b/2$. This is a
one-step estimate between sampled times. Neither moving
level set is required to be nested.

\emph{3. Fixing the witness.}
Suppose $s_P(t+w)>s_Q(t)+\eta$ and fix a row $x$ realizing
the minimum entry of $P^{t+w}$. In a doubly stochastic
chain the minimum of any fixed row is nondecreasing with
time. At every $j$ between $t$ and $t+w$ this same row
of $P^j$ therefore has minimum at most
$(1-s_P(t+w))/N$. Every row of $Q^j$ has minimum at
least $(1-s_Q(t))/N$. Apply Parts 1 and 2 to the paired
row at $j=t,t+v,t+2v,\ldots$. More than $2/b$ such
decreases are impossible, so $w\le(2/b+1)v$. This
proves~\eqref{eq:shift-crit} with a sufficiently large constant. Reverse the roles
for the other inequality.

At a separation cutoff time $T$ one has $\tau=o(T)$:
the eigenfunction lower bound
$\lambda_2^{2T}/2\le d(2T)\le s(2T)$ \cite[Section~12.2]{LPW}
proves this for the common second eigenvalue $\lambda_2$. The two
shifts now imply cutoff transfer.
\end{proof}

\section{Total variation at the cube-root scale}
\label{sec:raw-tv}
Only the ordinary power sums at the time in question
are used in this section. Write
\(d(p)=\sum_i(1/N-p_i)_+\).

\begin{theorem}\label{th:raw-tv}
If probability vectors \(p,q\) have the same first \(r\)
power sums, then
\[
               |d(p)-d(q)|\le C\sqrt{N/r^3}.
\]
If \(r=\Omega(N^{1/3})\), either limit \(d(p)\to0\)
or \(d(p)\to1\) forces the same limit for \(d(q)\),
and conversely. Thus for chains matching these moments
at every paired start and time,
\begin{enumerate}
\item \(r/N^{1/3}\to\infty\) implies uniform agreement of
the entire TV curves up to \(o(1)\), even start by start,
\item \(r=\Omega(N^{1/3})\) suffices for TV cutoff on
either side to imply cutoff of the other at the same
asymptotic location.
\end{enumerate}
\end{theorem}

\begin{proof}
For the quantitative bound suppose \(16\le r<N\), with
smaller \(r\) trivial and larger \(r\) covered by Newton's
identities. Put \(h=1/N,\ u=8/r,\ k=\lfloor r/4\rfloor\).
Write \(A(x)=\prod_{z>u}(1-x/z)\) for the polynomial
using both vectors, of degree at most \(r/4\).
The Taylor series of \(1/A(x)\) at zero has nonnegative
coefficients by the geometric series. Let \(D_k\) be
its truncation to degree \(k\). Thus \(0\le A D_k\le1\)
on \([0,u]\). On \([0,h]\) we have
\[
          1-A(x)D_k(x)
        \le 2^{-k}/A(2h)
        \le 2^{-k}(4/3)^{r/4}
        \le C e^{-c_1r}.
\]

We need a degree \(2k-2\) polynomial approximation
to \(H(x)=(h-x)_+\) on \([0,u]\).
Under \(x=u(1-\cos\theta)/2\), the even periodic
function \(H(x(\theta))\) is Lipschitz with constant
at most \(\sqrt{uh}\), since
\(|x'(\theta)|=\sqrt{x(u-x)}\) where \(x<h\).
Convolve it with the probability density proportional on
\([-\pi,\pi]\) to
\[
                 \left(\frac{\sin(k\theta/2)}
                                   {\sin(\theta/2)}\right)^4 .
\]
The displayed function has integral at least \(c_2 k^3\)
by restricting to \(|\theta|\le1/k\). Its first absolute
moment before normalization is \(O(k^2)\) by bounding
it by \(C\min\{k^4,|\theta|^{-4}\}\).
The convolution is an even trigonometric polynomial of
degree at most \(2k-2\), by the geometric sum formula.
It therefore gives a polynomial \(B(x)\) of that degree
with uniform error \(O(\sqrt{uh}/k)\).

The test \(A D_k B\) has degree at most \(r\), and
on the two lists it agrees with \(H\) up to
\(O(\sqrt{uh}/k+h e^{-c_1r})\).
Indeed above \(u\) both vanish, and elsewhere use the
two estimates on \(A D_k\), with \(H=0\) above \(h\).
Summing the pointwise error over both lists proves the
quantitative assertion.

For the endpoint assertions replace \(r\) by
\(R=\min(r,\lfloor N^{1/3}\rfloor)\), so \(R\asymp N^{1/3}\),
and redefine \(u=8/R,\ k=\lfloor R/4\rfloor\) and \(A\)
accordingly. Put
\[
             F_k(x)=
             \left(\frac{\sin(k\theta/2)}
                              {k\sin(\theta/2)}\right)^2
       \quad\text{when }x=u\sin^2(\theta/2).
\]

This is a polynomial of degree at most \(k-1\),
with value one at zero and range in \([0,1]\) on
\([0,u]\). For fixed \(b\in[0,1]\) the test
\[
              Z_b(x)=A(x)
                    \big[1-(F_k(x)-F_k(bh))^2\big]
\]
has degree at most \(R\), takes values in \([0,1]\)
on both lists, and vanishes at all their entries above
\(u\).

For any sequence of entries of the two lists one has
\[
                    Z_b(x)\longrightarrow1
                    \quad\Longleftrightarrow\quad
                    Nx\longrightarrow b .
\]
Here are details for this localization statement.
The parameter \(v=k\sqrt{h/u}\) is bounded away from
zero and is at most \(1/4\). In the variable
\(w=k\sqrt{x/u}\) one has, uniformly on compact sets,
\[
  F_k(x)=
    \left(\frac{\sin(k\arcsin(w/k))}{w}\right)^2
              \longrightarrow (\sin w/w)^2
\]
with the continuous convention at zero. Also \(F_k(x)\le
1/w^2\) when \(w>0\). The reference value \(F_k(bh)\)
is bounded away from zero. Thus \(Z_b(x)\to1\)
forces \(w\) bounded and \(F_k(x)-F_k(bh)\to0\).
On a subsequence with \(v\to v_0\), any limiting \(w\)
must equal \(\sqrt b\,v_0\), since \((\sin w/w)^2\)
decreases strictly on \([0,\pi]\) and is at most
\(1/\pi^2\) beyond that interval. This proves one
direction. Conversely if \(Nx\to b\) then the two kernel
values approach one another, and
\(1-A(x)\le x\sum_{z>u}1/z=O(R^2/N)=o(1)\).

Let \(I\) be a uniformly chosen index.

By this localization and boundedness, convergence
\(Np_I\to b\) in probability is equivalent to
\(\mathbb E Z_b(p_I)\to1\). The expectations agree for
the two vectors. Finally
\[
       d(p)=\tfrac12\mathbb E|Np_I-1|
               =1-\mathbb E\min\{Np_I,1\}.
\]
The limit zero is equivalent to \(Np_I\to1\) in
probability, and the limit one to \(Np_I\to0\)
in probability. These are the two required cases.
For chains, apply the estimates to arbitrary sequences
of starting rows and times. In particular a maximizing
row on either side can be chosen separately at each
time, proving the worst-start conclusions.
\end{proof}

\section{Sharpness of the endpoint estimate, including the logarithm}
\label{sec:raw-sharp}

We prove sharpness for the discrepancy of whole separation
curves in supremum norm. The witness below occurs at the
first step. It makes no assertion about a divergent
cutoff time.

\begin{theorem}\label{th:raw-sharp}
For all sufficiently large \(N\) and
\(1\le r\le N/8\) there are irreducible symmetric
half-lazy chains \(P,Q\) on \(N\) points with the following
properties.
\begin{enumerate}
\item The diagonal blocks of every power agree for a
partition into two parts. In particular all point returns
match.
\item For each start \(x\), every \(1\le j\le r\)
and any nonnegative integers \(t_1,\ldots,t_j\),
\[
          \sum_y\prod_{l=1}^j P^{t_l}(x,y)
              =\sum_y\prod_{l=1}^j Q^{t_l}(x,y).
\]
\item For an absolute \(c>0\),
\[
       |s_P(1)-s_Q(1)|\ge
                c\min\{1,N\log^2(2N)/r^3\}.
\]
\end{enumerate}
\end{theorem}

\subsection{A moving endpoint and equal-weight moments}
\begin{lemma}\label{lem:raw-end}
For all sufficiently large integers \(r\) there are two
lists of the same length \(n=r+O(\sqrt r)\) of positive
real numbers with the first \(r\) power sums identical,
one having maximum one and the other maximum
\[
                       1+\Delta,\qquad
           \Delta=\frac{\log^2 r}{256 r^2}.
\]
All entries except the specified maxima are strictly
less than one.
\end{lemma}

\begin{proof}
For \(1\le i\le r\) put
\[
   \theta_i=\frac{\pi(i-1/2)}r,\qquad
   x_i=\frac{1+\cos\theta_i}2,\quad
   d_i=\min\{i,r+1-i\},\quad
   n_i=\left\lceil\frac{\sqrt r}{i^2}\right\rceil.
\]

The first list consists of \(1\) and \(n_i\) copies of
each \(x_i\), so its length is \(r+O(\sqrt r)\).
Move the distinguished entry along \(1+s\),
\(0\le s\le\Delta\). For distinct nodes \(y_i\)
let
\[
       L_i(z;y)=\prod_{j\ne i}
                    \frac{z-y_j}{y_i-y_j}.
\]
Move the other entries in groups of the given
multiplicities by solving
\[
         y_i(0)=x_i,\qquad
         y_i'(s)=-L_i(1+s;y(s))/n_i .
\]
The right hand side is smooth on the distinct-node
set. While the solution exists, for \(1\le k\le r\)
the derivative of
\((1+s)^k+\sum_i n_i y_i(s)^k\) is zero by
Lagrange interpolation of \(z^{k-1}\) at \(1+s\).

We justify existence on the full interval. Use the
closed neighbourhood
\[
      |y_i-x_i|\le\epsilon d_i/r^2,
                  \qquad \epsilon=(\log r)^{-2}.
\]
The trigonometric difference formula gives
\[
   1-x_i\ge c_1 i^2/r^2,\quad
   x_i\ge c_1(r+1-i)^2/r^2,\quad
   |x_i-x_j|\ge c_1 |i-j|(d_i+d_j)/r^2 .
\]
For the last bound the two sine factors are bounded
below by constants times \(|i-j|/r\) and
\(\min(i+j-1,2r-i-j+1)/r\), respectively.
In particular the neighbourhood lies in the open set of
distinct nodes in \((0,1)\). There, for \(z\ge1\),
\[
 \frac{|L_i(z;y)|}{|L_i(z;x)|}
 \le \exp\!\left(
       C\epsilon\sum_{j\ne i} (j^{-1}+|i-j|^{-1})
                        \right)\le 2
\]
for large \(r\).

Indeed a numerator factor changes relatively by at most
\(C\epsilon/j\) and a denominator factor by at most
\(C\epsilon/|i-j|\).

At the original nodes use the polynomial \(T_r(2z-1)\)
and its derivative at \(x_i\). Uniformly on
\(0\le s\le\Delta\),
\[
 |L_i(1+s;x)|=
   \frac{T_r(1+2s)\sin\theta_i}{2r(1+s-x_i)}
     \le C r^{1/8}\,\frac{d_i}{i^2}.
\]
Here \(\operatorname{arcosh}(1+2s)\le2\sqrt s\),
so \(T_r(1+2s)\le e^{2r\sqrt\Delta}=r^{1/8}\).
Dividing by \(n_i\) gives \(|y_i'|\le C r^{-3/8} d_i\).
Over the entire prescribed time this permits a displacement
of at most
\[
        C r^{-3/8}d_i\Delta
                          =o(\epsilon d_i/r^2)
\]
uniformly in \(i\). The solution cannot exit the
neighbourhood and extends to the full interval by
compactness. Taking the final list proves the lemma.
\end{proof}

\subsection{Converting the two lists into all-time moment identities}
\begin{proof}[Proof of Theorem~\ref{th:raw-sharp}]
Take the larger-maximum list positively and the other
negatively, concatenate, and divide by \(1+\Delta\).
The resulting vector \(v\) of length \(d=2n\) satisfies
\[
   \max v_i=1,\qquad \min v_i=-1/(1+\Delta),\qquad
         \sum_i v_i^j=0\quad(1\le j\le r,\ j\text{ odd}).
\]
Use disjoint copies \(A,B\) of its index set and put
the remaining \(N-2d\) points in \(T\), nonempty for
large \(N\) in the stated range.

Use off-diagonal weights \(1/(4N)\) except between
\(A,B\), where for \(P,Q\), respectively, use
\[
                 \frac1{8d}(1\pm v_i v_j).
\]
Use transpose weights in reverse and complete by holding.
The cross-row total is \(1/8\) in either case and the
remaining off-diagonal weight is at most \(1/4\).
Both chains are irreducible by \(T\).

The space of functions constant on each of \(A,B,T\)
has common action. On the contrast spaces of \(A,B\)
the diagonal blocks are scalar and their coupling is
\(\pm vv^{\mathsf T}/(8d)\). Negating the \(B\)
contrasts therefore conjugates the actions. The
\(T\)-contrasts have common scalar action and are
uncoupled. This proves the block claim with parts
\(A\cup T\) and \(B\). Moreover the cross entries at
every time \(t\) have the form
\[
                   a_t\pm b_t v_i v_j
\]
for common scalars \(a_t,b_t\), by restricting to the
two lines spanned by \(v\) in their respective copies.
Expanding any product across the specified times,
the only sign-sensitive terms have an odd power of
the destination coordinate of \(v\). Their sums vanish,
also in the reverse direction.

The minus sign gives a zero entry at step one, whereas
the plus sign gives minimum
\[
      \min\left\{\frac1{4N},
                     \frac{\Delta}{8d(1+\Delta)}\right\}.
\]
After multiplying by \(N\), this gives the stated
bound since \(\log r\ge (\log N)/4\) for
\(r\ge N^{1/4}\), and for smaller \(r\) the minimum
after scaling is eventually \(1/4\) uniformly for
\(r\) above the fixed threshold of
Lemma~\ref{lem:raw-end}. For bounded smaller \(r\)
use the construction for that fixed threshold.
\end{proof}

\subsection{A four-line label list with a logarithmic gain}
\label{sec:raw-four}
The construction of Section~\ref{sec:gates} needs labels on the unit
circle rather than on a line. We obtain them from the lists of
Lemma~\ref{lem:raw-end}.
The labels are counted with multiplicity.

\begin{lemma}\label{lem:raw-four}
For each sufficiently large integer \(r\) there is a list
of \(d\asymp r\) points \((v_i,w_i)\) on the unit circle
with
\begin{align*}
 &\max_i v_i=1,\qquad \min_i v_i=-1+\delta,\qquad
        \delta\asymp \log^2(2r)/r^2,\\
 &\sum_i v_i w_i=0,\qquad
        \sum_i v_i^2=\sum_i w_i^2=d/2 .
\end{align*}
For every polynomial \(F\) of total degree at most \(2r\),
\begin{equation}\label{eq:raw-four-sign}
    \sum_i F(v_i,w_i)=\sum_i F(-v_i,-w_i).
\end{equation}
In particular any product of at most \(r\) polynomials of
degree at most two can be used, with unrelated coefficients
in each factor.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:raw-end} at order \(2r\). Concatenate
the larger-maximum list and the negative of the other
list, then divide by \(1+\Delta\). In this scalar list
of size \(d_0\) every odd power sum through order \(2r\)
vanishes, and its extrema are \(1\) and
\(-1/(1+\Delta)\). If the mean square is \(\mu\),
adjoin \(d_0\) pairs of values \(\pm\zeta\), where
\[
                  \zeta^2=3/4-\mu/2 .
\]
Now the mean square is exactly \(1/2\); the added values
have modulus at most \(\sqrt3/2\) and do not affect the
extrema for large \(r\).

For each resulting entry \(v\), take both labels
\[
            (v,\sqrt{1-v^2}),\qquad(v,-\sqrt{1-v^2}),
\]
retaining both even at \(v=1\). Thus \(d=6d_0\)
and \(\delta=\Delta/(1+\Delta)\). The second moments
are as claimed. An odd-total-degree monomial \(v^a w^b\)
sums to zero: if \(b\) is odd the two labels cancel,
while for \(b\) even this reduces to twice the sum
of the odd polynomial \(v^a(1-v^2)^{b/2}\) of the
same degree. This proves \eqref{eq:raw-four-sign}.
\end{proof}

Write
\begin{equation}\label{eq:four-lines}
   p(v,w)=\tfrac12(1+v,\,1-v,\,1+w,\,1-w),\qquad
   \kappa=(1\ 2)(3\ 4).
\end{equation}
These four entries are nonnegative, their sum is two
and their squared sum is \(3/2\). Also
\(p(-v,-w)=\kappa p(v,w)\).
Consequently the involution
\((v,w,j)\mapsto(-v,-w,\kappa j)\)
preserves sums over labels and four lines for expressions
of degree at most \(2r\) in \((v,w)\) at each fixed
line index \(j\). This follows by first reindexing the
four lines and then applying \eqref{eq:raw-four-sign};
it does not require the label multiset itself to be
centrally symmetric. On the first two lines, writing
\(p_i=p(v_i,w_i)\),
\[
  p_{i,1}p_{k,1}+p_{i,2}p_{k,2}
                 = (1+v_i v_k)/2\ge\delta/2 ,
 \qquad
  p_{i,1}p_{k,2}+p_{i,2}p_{k,1}
                 = (1-v_i v_k)/2 .
\]
The latter quantity vanishes when \(v_i=v_k=1\).

The order of the gap is optimal under these algebraic
requirements when the number of labels is polynomial
in \(r\). Apply the nonnegative test
\[
        T_r\left(1+\frac{2(t-1+\delta)}{2-\delta}\right)^2
\]
to the scalar list and its reflection. Its degree is
\(2r\) and it is bounded by one on the reflected list
in \([-1,1-\delta]\). On the original list its value
at \(1\) is therefore at most \(d\), so
\(\delta=O(\log^2(2d)/r^2)\) by the hyperbolic cosine
formula. Here the mean-zero identity gives \(0\le\delta<1\).

\section{Tools for the construction}
\label{sec:tools}
The chains of Section~\ref{sec:gates} are assembled from many copies
of one killed walk on a binary tree, a large region in which the
walk is refreshed, and one additional state. This section collects
the facts about these pieces that are used there. Throughout,
\[
      m\ge1,\qquad a=8m,\qquad b=2^m-1 .
\]

\subsection{The killed tree walk}
Let $\mathbb T_m$ be the complete binary tree whose vertices are the
binary addresses $v\in\{0,1\}^{<m}$, so that $|\mathbb T_m|=b$.
The \emph{remaining depth} of $v$ is $\rd(v)=m-|v|\in\{1,\ldots,m\}$;
the root has remaining depth $m$ and the leaves have remaining
depth one. Let $B$ be the symmetric substochastic matrix on
$\mathbb T_m$ with weight $1/8$ on every tree edge, with killing
probability $1/4$ at every leaf, and with the rest of each row on
the diagonal. Every diagonal entry of $B$ is at least $5/8$.
For a start $x$ write $(X_s)_{s\ge0}$ for the walk with kernel $B$
and $H_x\ge1$ for its killing time. In the chains below a killed
walk is sent to a uniform point of a large set $T$, and $H_x$ is
the first entrance time to $T$.

\begin{lemma}[Concentration of the descent]\label{lem:tree-path}
There are absolute constants $C,c>0$ such that for all $m$ and
all $x\in\mathbb T_m$, with probability at least
$1-Cm\exp(-cm^{1/3})$,
\begin{equation}\label{eq:tree-path}
 \left|\frac{H_x}{a}-\frac{\rd(x)}m\right|\le 3m^{-1/3},\qquad
 \left|\frac{\rd(X_s)}m-\frac{\rd(x)}m+\frac sa\right|\le 2m^{-1/3}
                       \quad(0\le s<H_x).
\end{equation}
\end{lemma}
\begin{proof}
Let $\xi_1,\xi_2,\ldots$ be independent with values $1,-1,0$ taken
with probabilities $1/4,1/8,5/8$, and put $S_k=\xi_1+\cdots+\xi_k$,
so that $\mathbb ES_k=k/8$. The depth $D_s=|X_s|$ evolves by adding
$\xi_{s+1}$, except that a step $-1$ at the root is suppressed, and
the walk is killed when the depth would reach $m$. Hence, before
killing, $D_s=D_0+S_s+L_s$ with
$0\le L_s\le\max_{k\le s}(-S_k)_+$.
By Hoeffding's inequality and a union bound, the event
\[
        |S_k-k/8|\le m^{2/3}\qquad\text{for all }k\le 3a
\]
fails with probability at most $6a\exp(-m^{1/3}/48)$.
On this event $L_s\le m^{2/3}$, so
$|D_s-D_0-s/8|\le2m^{2/3}$ for $s\le3a$ before killing.
Since $\rd=m-D$ and $s/(8m)=s/a$, this is the second bound.
For $s<H_x$ we have $D_s<m$, hence
$s/8<\rd(x)+2m^{2/3}$; in particular $H_x\le 3a$ for large $m$,
and small $m$ are covered by the constant $C$. At the killing
time the depth reaches $m$, so $H_x/8\ge\rd(x)-2m^{2/3}$.
Dividing by $m$ gives the first bound.
\end{proof}

\begin{lemma}[Survival]\label{lem:tree-survival}
For every start, $\Pr(H_x>16m)\le e^{-m/32}$.
\end{lemma}
\begin{proof}
In the notation of the previous proof the reflected depth is at
least $D_0+S_s$. If the walk survives to time $16m$ then
$S_{16m}<m$, while $\mathbb ES_{16m}=2m$. Hoeffding's inequality
for increments in $[-1,1]$ bounds the probability by
$\exp(-2m^2/(4\cdot16m))$.
\end{proof}

\begin{lemma}[Spectral radius]\label{lem:tree-radius}
The symmetric matrix $B$ has operator norm at most
\[
         \rho=1-\tfrac18(3-2\sqrt2)<1 .
\]
In particular every entry of $B^t$ is at most $\rho^t$.
\end{lemma}
\begin{proof}
The quadratic form of $I-B$ is
\[
    \frac18\sum_{v\to w}(f(v)-f(w))^2+
                          \frac14\sum_{\text{leaves }v} f(v)^2 ,
\]
the first sum being over parent--child edges. For a parent value
$x$ and a child value $y$ use
$(x-y)^2\ge(1-1/\sqrt2)x^2+(1-\sqrt2)y^2$.
A vertex with children receives $2-\sqrt2$ from its two
children and, unless it is the root, $1-\sqrt2$ from its parent.
A leaf receives $1-\sqrt2$ from its parent and $2$ from the
killing term. In every case the coefficient of $f(v)^2$ is at
least $3-2\sqrt2$. Since $B$ is nonnegative and symmetric, its
norm is its largest eigenvalue.
\end{proof}

\subsection{Sums over a single crossing}
Let $\psi:[1,2]\to[0,1]$ be nonincreasing and Lipschitz with
constant at most $m^{1/4}$; we call such a function a
\emph{template}. Put $\eta=m^{-1/4}$ and
\begin{equation}\label{eq:q-def}
 G_\psi(z)=\begin{cases}1-\psi(2-z),&0\le z\le1,\\
                       1-\psi(1),&1<z\le2,\end{cases}
 \qquad
 q_\psi(z)=
 \begin{cases}
 2,&0\le z\le \eta,\\
 G_\psi(z)/(az),&\eta<z\le2 .
 \end{cases}
\end{equation}
Then $G_\psi$ is nonincreasing with the same Lipschitz constant,
and $0\le q_\psi\le2$.

Let $x,y$ be vertices of two copies of $\mathbb T_m$ and let
$X,Y$ be independent killed walks from them, with killing times
$H_x,H_y$. For an integer $t\ge1$ and a function
$q:[0,2]\to[0,2]$ define
\begin{equation}\label{eq:crossing-sum}
\begin{aligned}
 \Pi_t(x,y)&=\Pr(H_x+H_y\le t),\\
 \Sigma_t^{q}(x,y)&=\mathbb E\sum_{j=0}^{t-1}
      \mathbf1_{\{H_x>j,\ H_y>t-1-j\}}\,
       q\!\left(\frac{\rd(X_j)+\rd(Y_{t-1-j})}m\right).
\end{aligned}
\end{equation}
The first term will account for trajectories that pass through
the large region, and the second for trajectories that use
exactly one direct link between the two trees, weighted by $q$.

\begin{lemma}[Crossing sums]\label{lem:crossing}
Fix $1<c<2$ and put $t=\lfloor ca\rfloor$. There is a sequence
$\varepsilon_m(c)\to0$, depending only on $m$ and $c$, such that
the following hold for all $x,y$ and every template $\psi$.
\begin{enumerate}
\item If $q\ge1$ pointwise, then
      $\Pi_t(x,y)+\Sigma_t^{q}(x,y)\ge1$.
\item $\Pi_t(x,y)+\Sigma_t^{q_\psi}(x,y)\ge1-\psi(c)-\varepsilon_m(c)$.
\item If $x$ and $y$ are the two roots, then
      $\Pi_t(x,y)+\Sigma_t^{q_\psi}(x,y)\le1-\psi(c)+\varepsilon_m(c)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The number of indices $j$ at which both indicators hold is
\[
           J_t=(\min\{t,H_x\}+\min\{t,H_y\}-t)_+ ,
\]
and $J_t\ge1$ whenever $H_x+H_y>t$, since both killing times are
positive integers. This proves the first assertion.

Let $\mathcal G$ be the event that both walks
satisfy~\eqref{eq:tree-path}, and write $\omega=3m^{-1/3}$.
The complement has probability $O(m\exp(-cm^{1/3}))$, and every
summand in~\eqref{eq:crossing-sum} is at most two, so the
contribution of $\mathcal G^c$ to $\Sigma_t^{q_\psi}$ is at most
$2t\Pr(\mathcal G^c)=o(1)$. Put
\[
    v=\frac{\rd(x)+\rd(y)}m-\frac ta,\qquad z_0=2-c\in(0,1),
\]
so that $v\le z_0+1/a$. On $\mathcal G$, for large $m$, both
killing times are at most $t$, hence
\[
  |J_t/a-v_+|\le 2\omega,\qquad
     z_j:=\frac{\rd(X_j)+\rd(Y_{t-1-j})}m
                      =v+\frac1a+\theta_j,\quad|\theta_j|\le2\omega,
\]
at every index $j$ counted by $J_t$.

If $v\le\eta/2$, then on $\mathcal G$ every counted index has
$z_j\le\eta$ because $\omega=o(\eta)$, so its weight is $2\ge1$.
As in the first assertion, the two terms sum to at least
$1-\Pr(\mathcal G^c)$.

If $v>\eta/2$, then on $\mathcal G$ we have
$J_t\ge av(1-4\omega/\eta)$. For a counted index with
$z_j>\eta$, monotonicity and the Lipschitz bound give
\[
 G_\psi(z_j)\ge G_\psi(z_0+2/a+2\omega)
        \ge G_\psi(z_0)-m^{1/4}(2/a+2\omega),
 \quad \frac1{z_j}\ge\frac{1}{v}\Bigl(1-\frac{2/a+4\omega}{\eta}\Bigr),
\]
so the weight is at least $(G_\psi(z_0)-o(1))/(av)$. The same lower
bound holds trivially when $z_j\le\eta$, as then the weight is
two and $av>a\eta/2\to\infty$. Multiplying by $J_t$ gives
$\Sigma_t^{q_\psi}\ge G_\psi(z_0)-o(1)$, with an error depending
only on $m$. Since $G_\psi(z_0)=1-\psi(c)$, this proves the
second assertion.

For two roots, $v=2-t/a\in[z_0,z_0+1/a]$. On $\mathcal G$ we have
$(H_x+H_y)/a\ge2-2\omega>t/a$, so $\Pi_t\le\Pr(\mathcal G^c)$.
Moreover $J_t\le a(v+2\omega)$ and every counted index has
$z_j\ge z_0-2\omega>\eta$ for large $m$, whence its weight is at
most
\[
      \frac{G_\psi(z_0-2\omega)}{a(z_0-2\omega)}
      \le\frac{G_\psi(z_0)+2\omega m^{1/4}}{a(z_0-2\omega)} .
\]
Multiplying by $J_t$ gives
$\Sigma_t^{q_\psi}\le G_\psi(z_0)+o(1)$, where the error now
depends on $m$ and on $c$ through $z_0$.
\end{proof}

\subsection{A fixed finite list of templates}
\begin{lemma}[Ramps]\label{lem:ramps}
For $1\le j,l\le m$ let $c_j=1+j/m$ and
\[
       \psi_{j,l}(c)=\frac lm
               \min\{1,\max\{0,(c_j-c)/\eta\}\},
       \qquad \eta=m^{-1/4}.
\]
These $m^2$ functions are templates. For every nonincreasing
$\phi:(1,2)\to[0,1]$ there are sets
$E_m\subseteq\{1,\ldots,m\}^2$ such that, for every $1<c<2$,
\[
       \max_{(j,l)\in E_m}\psi_{j,l}(c)\longrightarrow\phi(c)
       \qquad(m\to\infty),
\]
with the convention that an empty maximum is zero.
\end{lemma}
\begin{proof}
Each ramp is nonincreasing with slope at most $(l/m)/\eta\le m^{1/4}$.

We first approximate $\phi$ by slowly varying functions. Enumerate
a countable dense subset of $(1,2)$ together with all
discontinuities of $\phi$. Interpolate $\phi$ linearly at the
first $k$ listed points and extend constantly outside them. The
result is nonincreasing with values in $[0,1]$. Letting
$k=k(m)\to\infty$ slowly enough gives nonincreasing functions
$\phi_m:[1,2]\to[0,1]$ with Lipschitz constant at most $m^{1/8}$.
They eventually agree with $\phi$ at each listed point, and by
monotonicity they converge to $\phi$ at every continuity point as
well. Hence $\phi_m\to\phi$ pointwise on $(1,2)$.

For each $j$ put $l_j=\lfloor m\phi_m(c_j)\rfloor$ and let
$E_m$ consist of the pairs $(j,l_j)$ with $l_j\ge1$. Fix
$1<c<2$. A ramp $\psi_{j,l_j}$ vanishes at $c$ unless $c_j>c$,
and then its value is at most $l_j/m\le\phi_m(c_j)\le\phi_m(c)$.
Conversely, for large $m$ there is a first grid point
$c_j\ge c+\eta$. Its ramp has full height at $c$, so the maximum
is at least
\[
   \phi_m(c_j)-\frac1m\ge
           \phi_m(c)-m^{1/8}(\eta+1/m)-\frac1m .
\]
Both bounds tend to $\phi(c)$.
\end{proof}

\subsection{One additional state}
Let $K$ be a symmetric stochastic matrix on a set of $n$ points,
called the bulk, and let $N=n+1$. For $0<\beta<1$ put
\[
     \lambda=1-\beta,\qquad \gamma=1-\beta/N .
\]
Adjoin one state $\star$. Let $P$ have bulk block $\gamma K$,
entries $\beta/N$ between $\star$ and every bulk point, and
$P(\star,\star)=1-n\beta/N$. Then $P$ is symmetric and stochastic.

\begin{lemma}[Cone formula]\label{lem:cone}
For all $t\ge0$ and bulk points $x,y$,
\begin{equation}\label{eq:cone}
  P^t(x,y)=
  \gamma^t\bigl(K^t(x,y)-1/n\bigr)+\frac1N+\frac{\lambda^t}{nN},
  \qquad
  P^t(\star,\cdot)=\pi+\lambda^t(\delta_\star-\pi),
\end{equation}
where $\pi$ is uniform on the $N$ states. Consequently
\begin{equation}\label{eq:cone-sep}
      s_{P}(t)=
           \max\bigl\{\lambda^t,\,
                   (N/n)\gamma^t s_K(t)-\lambda^t/n\bigr\}.
\end{equation}
\end{lemma}
\begin{proof}
Functions supported on the bulk with zero sum form an invariant
subspace on which $P$ acts as $\gamma K$. On the span of the
constants and of $g=\delta_\star-\mathbf1_{\rm bulk}/n$ the
matrix $P$ acts diagonally, with $Pg=\lambda g$. For a bulk point
$y$,
\[
   \delta_y=\bigl(\delta_y-\mathbf1_{\rm bulk}/n\bigr)
                    +\tfrac1N(\mathbf1-g) .
\]
Applying $P^t$ and evaluating at a bulk point or at $\star$
gives~\eqref{eq:cone}. The separation formula follows by taking
the minimum of $NP^t$ over the bulk block and over the row of
$\star$, whose diagonal entry exceeds $1/N$.
\end{proof}

The row from $\star$ is explicit and common to every choice of $K$.
The next lemma shows that at late times it is the worst start for
all the distances of Section~\ref{sec:setting} other than
separation.

\begin{lemma}[Late times]\label{lem:late}
Let $\beta=10^{-5}$. Suppose that $m$ and $N$ are sufficiently large and that the bulk kernel satisfies
$2d_K(16m)\le e^{-m/50}$. Then at every time
$t\ge16m$ the worst total variation distance, the worst relative
entropy and the worst centred $L^p$ distance of $P$, for every
$1\le p\le\infty$, are attained at the start $\star$.
\end{lemma}
\begin{proof}
Since $d_K\le\bar d_K\le2d_K$, the quantity $\bar d_K$ is
submultiplicative, and $\lfloor t/16m\rfloor\ge t/32m$
for $t\ge16m$,
\[
   d_K(t)\le\bar d_K(16m)^{\lfloor t/16m\rfloor}\le e^{-t/1600}
                         \qquad(t\ge16m).
\]
Put $\zeta(t)=2e^{-t/1600}$, so that $2d_K(t)\le\zeta(t)$.
By~\eqref{eq:cone}, the counting $\ell^1$ distance from $\pi$ of
any row of $P^t$ started in the bulk is at most
$\zeta(t)+2\lambda^t/N$. For $t\ge16m$ and $m$ large this is less
than $(1-1/N)\lambda^t$, which is the modulus of the entry at
$\star$ of the centred row from $\star$. Since counting $\ell^p$
norms decrease in $p$ and the conversion to stationary density
norms multiplies both rows by the same factor, the row from
$\star$ dominates in every centred norm, including total
variation.

For relative entropy write $\Phi(v)=v\log(Nv)-v+1/N\ge0$, so that
the relative entropy of a row is the sum of $\Phi$ over its
entries. First suppose $\lambda^t\ge N^{-1/2}$. The entry at
$\star$ of the row from $\star$ is at least $\lambda^t$, and its
term alone gives relative entropy at least
$\tfrac14\lambda^t\log N$ for large $N$. For a bulk row use
$\Phi(v)\le(1+\log N)|v-1/N|$ on $[0,1]$, which gives at most
$(1+\log N)(\zeta(t)+2\lambda^t/N)$. This is smaller, because
$t\ge16m$ and $m$ is large. If instead $\lambda^t<N^{-1/2}$, then
$t$ is so large that $\zeta(t)\le\lambda^{4t}$. The relative entropy
of a bulk row is at most its chi-square distance, which is at
most
\[
         N\bigl(\zeta(t)+2\lambda^t/N\bigr)^2=o(\lambda^{2t}),
\]
whereas the row from $\star$ has relative entropy at least
$2(1-1/N)^2\lambda^{2t}$ by Pinsker's inequality.
\end{proof}

\section{The critical order for arbitrary separation profiles}
\label{sec:gates}
We now construct, for every order $r=o(R_N)$, chains that agree in
all mixed coincidence moments through order $r$ and in every
worst-start distance other than separation, and whose separation
profiles are arbitrary. The construction inserts travel time between
two sets of labels. Section~\ref{sec:raw-barrier} explains why a
delay of this kind is needed.

\begin{theorem}\label{th:gates}
Let $r=r_N\ge1$ be integers. There exist $N_0$, a scale
$a=a_N\to\infty$ and, for every $N\ge N_0$, a nonempty family
$\mathcal F_N$ of chains on $N$ states with the three properties
below if and only if $r_N=o(R_N)$.
\begin{enumerate}
\item Any two members of $\mathcal F_N$ match mixed moments through
order $r_N$, that is, the numbers~\eqref{eq:mixed} agree at each
start, for all $1\le j\le r_N$ and all time lists. Moreover all
their powers agree entrywise on the two diagonal blocks of one fixed
partition of the state space into two parts.
\item Any two members of $\mathcal F_N$ have the same worst-start
total variation, relative entropy and centred $L^p$ distances, for
every $1\le p\le\infty$, at every integer time $t\ge0$. There is a
deterministic report $f_N$, of stationary conditional entropy
tending to zero, whose report laws are the same for all members of
$\mathcal F_N$ from every start.
\item Every sequence of members $P_N\in\mathcal F_N$ has total
variation cutoff at $a_N$. For every nonincreasing
$\phi:(1,2)\to[0,1]$ there is such a sequence with
\[
   s_{P_N}(\lfloor ca_N\rfloor)\longrightarrow
   \begin{cases}1,&0<c<1,\\ \phi(c),&1<c<2,\\ 0,&c>2.\end{cases}
\]
The value of $\phi$ is attained at every point of $(1,2)$,
including its discontinuities.
\end{enumerate}
When $r_N=o(R_N)$ one may take
$a_N\asymp\log(N\log^2(2r_N)/r_N^3)$ with absolute constants.
\end{theorem}

The family is fixed before the profile $\phi$ is chosen. Since
$s(2t)\le1-(1-\bar d(t))^2$ for reversible chains, where
$\bar d(t)$ is the largest total variation distance between two
rows at time $t$, total variation cutoff at $a_N$ forces the
separation limit to be one before $a_N$ and zero after $2a_N$.
The theorem says that below the critical order there is no further
constraint.

\begin{proof}[Proof of necessity]
Suppose families as in the theorem exist and $r_N$ is not
$o(R_N)$. Pass to a subsequence with $r_N\ge c_0R_N$. Choose the
profiles identically zero and identically one. At time
$\lfloor3a_N/2\rfloor$ the first separation distance tends to zero
and the second tends to one, although the two chains match row
moments through order $r_N$ at that time. This contradicts
Proposition~\ref{pr:raw-relative}.
\end{proof}

The argument uses only the row moments at one time and no return
constraint. In particular the same order restriction applies to the
mere existence of two matching chains with separation cutoff at
$a_N$ and at $2a_N$.

The rest of this section proves sufficiency. Assume $r=o(R_N)$.
Matching through a larger order implies matching through a smaller
one, so we may increase a bounded $r$ to a fixed integer exceeding
the thresholds of Lemmas~\ref{lem:raw-end} and~\ref{lem:raw-four},
at the cost of absolute factors. Define $l=\log(2r)$ and
\[
        G=\frac{N l^2}{r^3}.
\]
Then $G\to\infty$; this is equivalent to $r=o(R_N)$, as one sees by
distinguishing $r<N^{1/6}$ from larger $r$. Use
\[
 m=\lfloor(\log_2 G)/4096\rfloor,\quad
 a=8m,\quad b=2^m-1,\quad L=m^2,\quad s=4m,\quad n=N-1 .
\]
All estimates below are for sufficiently large $N$. Note that
$m\to\infty$, that $2^{4096m}\le G\le CN$ and that
$r\le N^{1/3+o(1)}$.

\subsection{Four private paths at each address}
\label{sec:gate-layout}
Use Lemma~\ref{lem:raw-four} with its $d\asymp r$ labels, written
$i\mapsto(v_i,w_i)$, its gap $\delta\asymp l^2/r^2$, and
$p_i=p(v_i,w_i)$ as in~\eqref{eq:four-lines}. Let $\psi_\ell$,
$1\le\ell\le L$, be the $m^2$ ramps of Lemma~\ref{lem:ramps} in
some fixed enumeration, and let $q_\ell=q_{\psi_\ell}$ be given
by~\eqref{eq:q-def}.

\paragraph{States}
The state space consists of $n$ bulk states and one additional
state $\star$. The bulk is the disjoint union of three sets.
\begin{itemize}
\item The \emph{ordinary} vertices $U$. For every
\emph{partnership} $1\le\ell\le L$ there are two families
$A_\ell$ and $B_\ell$, each consisting of $d$ copies of the tree
$\mathbb T_m$ indexed by the labels $i$. There is one further copy
$E$ of $\mathbb T_m$, without label. Thus $|U|=V=(2Ld+1)b$, and an
ordinary vertex outside $E$ has a partnership, a side, a label and
an address.
\item The \emph{path} vertices $\mathcal W$. To every labelled
ordinary vertex $x$ attach four private paths, indexed by
$j=1,\ldots,4$. Each consists of $s$ new vertices, numbered from
one to $s$ outward from $x$. Thus $|\mathcal W|=8sLdb$.
\item The \emph{terminal} states $T$, which are the remaining
$n-V-|\mathcal W|$ bulk states. In particular $|T|\sim n$.
\end{itemize}
Write $V_*=V+|\mathcal W|\le Cm^3rb$. Set
\[
       \epsilon=2^{-100m},\qquad
       g=\frac{2^{400m}}{\delta n},\qquad
       \alpha=m^{-4},\qquad \beta=10^{-5}.
\]
A useful bound is $dbg\le C2^{401m}/G=o(1)$.

\paragraph{Transitions}
All weights are symmetric, and every cost is subtracted from the
holding probability of the row concerned.
\begin{enumerate}
\item \emph{Trees.} On each of the $2Ld+1$ trees use the killed
walk $B$ of Section~\ref{sec:tools}: weight $1/8$ on every tree
edge, and total weight $1/4$ from each leaf spread uniformly over
$T$. Inside $T$ use a uniform refresh of mass $1/8$.
\item \emph{Low-weight links.} Join every pair of ordinary
vertices, including a vertex with itself, by a link of weight
$1/n$, except that for $x$ in a tree of $A_\ell$ and $y$ in a tree
of $B_\ell$ the weight is
\[
      \frac1n\,q_\ell\!\left(\frac{\rd(x)+\rd(y)}m\right).
\]
These weights do not depend on the labels.
\item \emph{Private paths.} Join $x$ of label $i$ to the first
vertex of its $j$th path with weight $\epsilon p_{i,j}$.
Consecutive vertices of one path have weight $1/16$. For each
partnership, join every path end of index $1$ or $2$ on the side
$A_\ell$ to all $db$ path ends of the \emph{matching} index on the
side $B_\ell$, with weight $g$ per edge. No such edges occur on
paths $3$ and $4$. Complete the off-diagonal probability of every
path vertex to exactly $1/4$ by equal weights to all points of $T$.
Thus every path vertex holds with probability exactly $3/4$, and
its leakage to $T$ is at least $1/8$ for large $N$.
\item \emph{Refresh.} From every state of $T\cup(U\setminus E)$
jump with probability $\alpha$ to a uniform point of that set. No
path vertex takes part.
\item \emph{The additional state.} The steps above define a
symmetric stochastic bulk kernel $K$. Adjoin $\star$ as in
Lemma~\ref{lem:cone}, with $\beta=10^{-5}$ and
$\gamma=1-\beta/N$, to obtain the full kernel $P$.
\end{enumerate}

\paragraph{Models}
A model is a set $\mathsf S\subseteq\{1,\ldots,L\}$ of
\emph{selected} partnerships. In step~3 the matching of indices is
the identity for an unselected partnership and the transposition
$(1\,2)$ for a selected one. All other rules are common. We write
$K_{\mathsf S}$ and $P_{\mathsf S}$ when the model matters, and
$\mathcal F_N=\{P_{\mathsf S}:\mathsf S\subseteq\{1,\ldots,L\}\}$.

\paragraph{The kernels are chains}
A tree row spends at most $3/8+2\epsilon+2V/n+\alpha$ off its own
point before $\star$ is adjoined, since $\sum_jp_{i,j}=2$ and
$q_\ell\le2$. A terminal row spends $1/8+\alpha+O(V_*/n)$.
Path rows hold with probability $3/4$, and $dbg=o(1)$ shows that
their completion to $T$ is possible. Adjoining $\star$ multiplies
bulk rows by $\gamma$. Hence every $P_{\mathsf S}$ is half-lazy for
large $N$. Some entrance weights $\epsilon p_{i,j}$ may vanish, but
every path vertex has direct access to $T$, as does every leaf, so
the chains are irreducible.

\subsection{Exact moments including all path vertices}
\label{sec:gate-moments}
Use the four vectors $\mathbf1=(1,1,1,1)$,
$e=(1,1,0,0)$, $d_*=(1,-1,0,0)$ and $p_i$ in
the path index. In this subsection a vector on one level
of the paths at a given address is a function of $(i,j)$,
with $i$ the label and $j$ the path index. Use two
orthogonal spaces locally:
\[
\begin{array}{c|cc}
   &\text{ordinary labels}&\text{one level of paths}\\\hline
 \mathcal E & \operatorname{span}\{1\}
      &\operatorname{span}\{\mathbf1,e,p_i\}\\
 \mathcal O & \operatorname{span}\{v_i\}
      &\operatorname{span}\{d_*,v_i p_i\}.
\end{array}
\]
All coefficients are allowed separately at every address,
level and family. Put all coordinates of $E,T,\star$ in
$\mathcal E$. Orthogonality follows by summing over labels
and indices, using $\sum v_i=0$, $\sum_j p_{i,j}=2$,
$\langle e,p_i\rangle=1$, $\langle d_*,p_i\rangle=v_i$
and $\|p_i\|^2=3/2$.

The two spaces reduce the kernel. To see this, ordinary
tree edges and edges within a private path transmit their
vectors without changing labels or path indices. The
entrance operator takes the product with $p_i$ in one
direction and the inner product with $p_i$ in the other,
up to a common factor. The latter operation maps the
three even vectors to $2,1,3/2$, and the two odd vectors to
$v_i,3v_i/2$. Ordinary low-weight links and refreshes
use only label sums. The probability of going to $T$ on
a path is a linear combination of $\mathbf1,e,p_i$:
the first and last levels use the indicated compensations,
and all other levels have constant leakage. The fixed
holding weight at every path vertex is essential.
The block connecting opposite ends, writing $e,d_*$
also for the vectors repeated on every label and address
of that family, is
\[
             \frac g2(ee^{\mathsf T}\ \pm\
                                  d_*d_*^{\mathsf T}).
\]
The plus sign is that of an unselected partnership. The entire dependence on the
model therefore lies in the odd spaces, and only the two
odd spaces of a partnership are coupled. On the
orthogonal remainder the actions are common, and there
is no coupling between families. This also follows by
symmetry and the displayed form of all cross-family terms.

Negating the odd space on the second side of a selected
pair conjugates between the two models. Hence powers
match on both principal blocks, dividing the partners and
placing the common coordinates on either side. For a fixed
start in one family only the entries ending in its partner
can change. At a fixed ordinary destination address, or
a fixed path address and level, those entries are of
the form $u_t\pm w_t$, now with $u_t$ in the corresponding
even space and $w_t$ in the odd space. Each is polynomial
of degree at most two in $(v_i,w_i)$ at a specified
destination index. The substitution
$(v_i,w_i,j)\mapsto(-v_i,-w_i,\kappa j)$ preserves all
even basis functions and negates all odd ones. On ordinary
vertices drop $j$. Thus~\eqref{eq:raw-four-sign} identifies
the sums of all products with at most $r$ factors,
including arbitrary time lists. This verifies the moments
even for starts internal to a private path.

\subsection{A common deterministic report}
Publish the states of $T$ and the state $\star$ by their individual
names, and use a single symbol for all of $U\cup\mathcal W$. All
principal powers on $T\cup\{\star\}$ agree entrywise across the
models, and so do their columns from every starting point, since
these coordinates belong to $\mathcal E$. A joint event specifying
any set of visits to named points therefore has a probability common
to all models, by the Markov property, and inclusion--exclusion gives
the law of every report history. The stationary conditional entropy
of the report is at most
\[
     \frac{V_*}{N}\log V_*
           = O\!\left(\frac{m^4 b\, r\, l}{N}\right)=o(1),
\]
by $r\le N^{1/3+o(1)}$ and $b\le G^{1/4096}\le (CN)^{1/4096}$.

\subsection{The passage of time separates the useful paths}
\label{sec:gate-density}
Use independent killed tree walks as in Section~\ref{sec:tools},
with killing times $H_x,H_y$; in the chain a killed walk has
entered $T$. Recall $V_*=V+|\mathcal W|$. At $t=O(a)$ a bulk walk
from an ordinary start couples to the original tree up to
the first terminal visit with error at most
$Ct(\epsilon+\alpha+V/n)=o(1)$. A path vertex hits $T$
quickly: until that event it can enter the ordinary set
at rate at most $\epsilon$ per step, and its probability
of not doing either by step $j$ is at most $(7/8)^j$.
The first hit gives a uniform terminal position. Its
distance to bulk equilibrium is $V_*/n=o(1)$.
From $T$ a refresh costs bounded mean time and the
exit probability per step is $O(V_*/n)$. By Lemma~\ref{lem:tree-path}, at time $\lfloor(1+\epsilon')a\rfloor$
every ordinary start has entered $T$ with probability $1-o(1)$,
while at time $\lfloor(1-\epsilon')a\rfloor$ a walk from a root
is still in its own tree with probability $1-o(1)$, on a set of
stationary mass $o(1)$. These estimates prove total variation
cutoff at $a$ in the bulk, uniformly over the models.

For $x,y\in U$ the normalized contribution to
$nK^t(x,y)$ from paths visiting $T$ is
\[
                  \Pr(H_x+H_y\le t)+o(1)
\]
To see this, split such a path at its first and last visits to
$T$ and reverse the final segment by symmetry. Every entrance
into $T$ is uniform on $T$, so the contribution is
\[
 \frac n{|T|}\sum_{u+w\le t}p_x(u)\,p_y(w)\,
          \Pr\nolimits_{\mathrm{unif}(T)}(X_{t-u-w}\in T),
\]
where $p_x(u)$ is the probability that the walk from $x$ first
enters $T$ at step $u$. The last factor is $1-O(tV_*/n)$ by the
bound on exits from $T$, and the first entrance times couple to
$H_x,H_y$ with error $o(1)$.
If one endpoint is a path vertex or a terminal, this
term already gives a lower bound $1-o(1)$ for every
fixed $c>1$, $t=\lfloor ca\rfloor$. In this assertion
use the rapid hitting estimate in place of one or
both ordinary times, and use a refresh when both endpoints
are terminals.

On $U\cup\mathcal W$, write the killed matrix of $K$
as $\widehat B+\widehat W$, where $\widehat W$ consists only of the low-weight links
on $U$ and the additional refresh restricted to $U$.
Thus $\widehat W\le C/n$ entrywise and its row and column sums
are $O(V/n)$. The matrix $\widehat B$ includes the private paths
and all their end links. Terms containing two or more
$\widehat W$ factors cost $O(t^2 V/n)=o(1)$ in normalized entries,
by bounding one such factor by its maximum entry.
In a term with one $\widehat W$ factor, replace the ordinary-to-ordinary
entries of the powers of $\widehat B$ by those of the original
killed trees. At step $i$ this costs at most
$Ci(\epsilon+\alpha+V/n)$ in absolute row or column sum
by the same coupling. The normalized one-link sum thus
changes by $O(t^2(\epsilon+\alpha+V/n))=o(1)$.
The refresh part of the one-link term costs $O(t\alpha)$.
Consequently the normalized density equals
\[
 \begin{aligned}
   n \widehat B^t(x,y)&+\Pr(H_x+H_y\le t)\\
      &+\mathbb E\sum_{j=0}^{t-1}
          {\bf1}_{\{H_x>j,\ H_y>t-1-j\}}
                         q(X_j,Y_{t-1-j})+o(1),
 \end{aligned}
\]
where $q=1$ outside partner blocks and
$q=q_\ell(z)$ inside one, with the relevant remaining
depths. All estimates are uniform in the chosen models.
For $1<c<2$ the last two terms give at least $1-o(1)$
outside partner blocks and $1-\psi_\ell(c)-o(1)$ inside,
by Lemma~\ref{lem:crossing}, parts~1 and~2. At opposite roots of
a partnership the latter estimate is an equality up to $o(1)$, by
part~3 of that lemma. The lemma involves only the bounded low
weights. It does not approximate the first term.

For an unselected partnership there is a direct
path from $x$ to $y$ of length $2s+1=a+1$: go along the
private path, use one end link, and return along the other
path. Pad at $x$ by holding. For fixed $1<c<2$ the available
integer time exceeds $a+1$ for large $N$. Sum over the
two path indices $j\in\{1,2\}$ that carry end links. The normalized contribution
is at least
\[
        n\,\epsilon^2 g\,16^{-(2s-2)}
              2^{-(t-2s-1)}\,\frac{\delta}{2}
                        \longrightarrow\infty
\]
because $n\epsilon^2g=2^{200m}/\delta$, while the product of the
remaining factors is at least $2^{-40m}\delta/2$.
Thus these pairs do not limit the minimum density.

For a selected partnership take two opposite roots with
$v_i=v_j=1$. Consider a trajectory contributing to $\widehat B^t$
between them. Its ordinary segments can change only the
address inside one labelled tree. Split the rest into
excursions from an ordinary point to the next ordinary
point with interiors entirely on the paths. Every excursion
using even one end link has length at least $2s+1$,
including when it returns to the same family.
For $t<2a$ there can be at most one such excursion.
It must have an odd number of end links to change families.
It must use index 1 at the first entrance and at the final
exit, since $p_{i,2}=p_{j,2}=0$ and the other two paths
are not connected at their ends. But an odd number of
partner links in this model exchanges the path indices $1$ and $2$.
This rules out the trajectory, including any intervening
backtracking among ends. Hence $\widehat B^t(x,y)=0$.

This proves separation equal to the maximum of the selected
templates up to $o(1)$ inside the interval. Before time $a$
in the limiting scale use the TV lower bound and after
$2a$ use the term $\Pr(H_x+H_y\le t)$. By~\eqref{eq:cone-sep} and $\lambda^t=o(1)$ at every positive
multiple of $a$, the additional state $\star$ changes none of these
limits, and its own row has total variation distance
$(1-1/N)\lambda^t$. Thus the separation distance of
$P_{\mathsf S}$ at $\lfloor ca\rfloor$ is
$\max_{\ell\in\mathsf S}\psi_\ell(c)+o(1)$ for $1<c<2$, uniformly
in $\mathsf S$, and Lemma~\ref{lem:ramps} supplies, for every
nonincreasing $\phi$, models attaining $\phi$ in the limit.

\subsection{No changes to any of the other worst-start curves}
Fix $t\ge1$. For an ordinary labelled start $x$ and the
corresponding address $x'$ of $E$ write $\mu$ and $\mu'$ for
the rows of $P^t$ from $x$ and from $x'$. The comparison is made
by a permutation
of the row coordinates aligning the starting trees,
fixing $T$ and $\star$. Let $F,F'$ be the corresponding
subprobabilities of remaining in the initial tree using
only its original edges and the part of holding left
after the additions. These are given by powers of the
killed tree block with the respective diagonal costs
subtracted, times $\gamma^t$.

The low-weight cost at a labelled vertex could now be
smaller than that at an address of $E$, since $q_\ell$
may vanish. But the difference of costs caused by links
alone is at most $2V/n=o(\alpha)$. Thus $F'\ge F$, and
for $1\le t\le16m$ the all-holding paths alone give
\begin{equation}\label{eq:gate-surplus}
 F(x)\ge2^{-t},\qquad
 F'(x)-F(x)\ge \tfrac12 t\gamma\alpha\,2^{-(t-1)} .
\end{equation}
Write $S=U\cup\mathcal W$. The total error on $S$ obeys
\begin{equation}\label{eq:gate-total}
  0\le(\mu-F)(S),\ (\mu'-F')(S)
               \le C t(\epsilon+V_*/n)=:\xi_t .
\end{equation}
Indeed taking a private path from the starting tree costs
at most $2t\epsilon$, and using a low-weight link at most
$2tV/n$. After a terminal entry, a uniform refresh or a
visit to $\star$, the mass that ends in $S$ costs at most
$O((t+1)V_*/n)$: a refresh puts only $O(V/n)$ mass
there, and any subsequent entry from $T$ or $\star$
has probability $O(V_*/n)$ per step.
No restriction on subsequent end crossings is needed.

Uniformly for $1\le t\le16m$ one has
\[
   \xi_t+V_*/N=o(t\alpha 2^{-2t})
\]
since $G\le C N$, $m\le(\log_2 N+O(1))/4096$ and
$V_*\le C m^3 b r\le N^{1/3+1/4096+o(1)}$.
By~\eqref{eq:gate-surplus} and~\eqref{eq:gate-total},
$\mu'(S)>\mu(S)>(V_*+1)/N$. The two probabilities at $\star$
agree by Lemma~\ref{lem:cone}. Each of the two rows is constant
on $T$, by the symmetry of the construction under permutations
of $T$, and since $|T|=N-1-V_*$ the two constants satisfy
$\mu'\le\mu\le1/N$.
For $\Phi(v)=|v-1/N|^p$, $1\le p\le2$, the loss summed
over $S\setminus\{x\}$ is at most $V_*/N+2\xi_t$.
Indeed the slope on the increasing interval is at most
two and the value on the decreasing interval is at most
$1/N$. The gain at $x$ is at least $c t\alpha 2^{-2t}$
by~\eqref{eq:gate-surplus}. For
$\Phi(v)=v\log(Nv)-v+1/N$, the loss is at most
$V_*/N+\xi_t\log N$, whereas the gain at $x$ is
at least $c t\alpha 2^{-t}\log N$ because
$\log(N2^{-t})\ge(\log N)/2$. This avoids any assumption
comparing $\log N$ with $\exp(m)$. For $p\ge2$
compare instead with the row from $\star$, in counting norms of
probability differences. By Lemma~\ref{lem:tree-radius} the
largest entry of $\mu$ is at most $\rho^t+\xi_t+2/N$, with
$\rho=1-(3-2\sqrt2)/8$, and
$\|\mu-\pi\|_{\ell^p}\le\|\mu-\pi\|_{\ell^2}
\le(\max_y\mu(y))^{1/2}$.
This is strictly smaller than $(1-1/N)\lambda^t$ for large $N$,
where $\lambda=1-10^{-5}$, since $\rho<\lambda^2$. The latter is
the modulus of the entry at $\star$ of the centred row from
$\star$.

For an initial path vertex define $d_t$ to be its TV
distance at time $t$. A direct entry to $T$ gives a
uniform position. As long as the chain remains on paths,
the mass going to $T$ is at least $\gamma/8$ and the
probability of entering an ordinary tree is at most
$\epsilon$. Thus for $1\le t\le16m$,
\[
      d_t\le(1-\gamma/8)^t+t(\epsilon+1/N)
                            +(V_*+1)/N
          \le 0.92\,\lambda^{2t}
\]
for all sufficiently large $N$. If $u$ is this row minus
uniform probability, its positive and negative parts
both have mass $d_t$ and the latter has entries at most
$1/N$. For $1\le p\le2$ this gives
\[
    \|u\|_{\ell^p}^p\le d_t^p+N^{1-p} d_t
       <\lambda^{pt}\big[(1-1/N)^p+(N-1)N^{-p}\big].
\]
The right hand side is the exact value from $\star$.
For $p\ge2$ use the $p=2$ upper bound and compare with
$(1-1/N)\lambda^t$ alone. The path-start KL is at most
$(1+\log N)d_t$, whereas the row of $\star$ has KL at least
$(1-1/N)\lambda^t\big(\log(N(1-1/N)\lambda^t)-1\big)$
by its single-coordinate term. Since $16m\le(\log_2 N)/128$
for large $N$, this last lower bound exceeds
$0.95\lambda^t\log N$ throughout the early interval.

At $16m$ all bulk starts have twice TV distance at most
$e^{-m/50}$ for the bulk matrix $K$. For tree starts use
the survival bound of Lemma~\ref{lem:tree-survival},
with additional error $O(m(\epsilon+V_*/n))$. The
refresh of rate $\alpha$ lands on a uniform subset of
relative mass $1-O(V_*/n)$, so it does not cost
$O(m\alpha)$ in this bound. For path starts use the
rapid leakage estimate and for terminal starts the
refresh of mass $1/8$. Lemma~\ref{lem:late} now applies at all times $t\ge16m$.
Thus every maximum is attained on $T,E$ or $\star$,
whose full rows are common. This includes time zero
by direct inspection and proves Theorem~\ref{th:gates}.

\section{Two meanings of the threshold}
\label{sec:two-meanings}
In the preceding results the order of a measurement is
the number of independent copies used in the coincidence.
There are two useful quantifier choices.

\begin{corollary}\label{cor:trichotomy}
For a prescribed integer sequence $r_N\ge1$ the following
statements hold for chains in the sense of
Section~\ref{sec:setting}.
\begin{enumerate}
\item A family realizing every intermediate separation
profile for all sufficiently large $N$, as in
Theorem~\ref{th:gates}, exists exactly when $r_N/R_N\to0$.
\item The assertion that matching all row moments through
$r_N$ always synchronizes separation cutoff, including its
location, holds exactly when $\liminf r_N/R_N>0$.
One can require mixed moments over arbitrary observation
times or merely the ordinary power sums tested separately
at each time, with identical answers.
\end{enumerate}
\end{corollary}
\begin{proof}
The first assertion is Theorem~\ref{th:gates}. The upper
implication in the second is Theorem~\ref{th:critshift}.
If the liminf is zero, use a subsequence with
$r_N/R_N\to0$. For those $N$ take the profiles identically
zero and identically $1/2$. The former has cutoff at $a$ and
the latter has no cutoff. For all remaining sufficiently
large $N$ take identical copies of the cutoff member
of Theorem~\ref{th:gates} constructed at fixed moment order.
These agree in all moments and have diverging cutoff times.
The first entire sequence has cutoff while the second
sequence fails on a subsequence. The lower construction
uses the stronger measurements and the upper estimate
only the weaker ones.
\end{proof}

The all-time supremum error is a different question.
At $r\asymp R_N$, the static witness of
Theorem~\ref{th:raw-sharp} can have a fixed positive error,
while Theorem~\ref{th:critshift} still forces cutoff to
agree. Exact equality at finite times is not a consequence
of synchronization. The transition probabilities of the chains
constructed in this paper are real numbers; we do not claim that
they can be chosen rational.

\section{An obstruction from three successive crossings}
\label{sec:raw-barrier}

The construction of Section~\ref{sec:gates} joins partner families
through long paths. A simpler design would join them directly, by a
single table of link weights indexed by pairs of labels, chosen so
that its rows have the required power sums. This section shows that
such designs cannot reach the critical order: three successive
crossings of a dense table refill the entries that the table was
meant to keep small. The result is not used elsewhere in the paper.
The limitation uses a bound on the entries of the table in relation
to their average. It need not hold for an arbitrary pair of chains.
\begin{theorem}\label{th:raw-barrier}
Let \(W,\widetilde W\) be nonnegative \(d\times d\)
matrices. Suppose the rows and columns of \(W\) all
have mean \(A>0\), and \(W_{ij}\le 2A\). Suppose each
row of \(\widetilde W\) has the same first \(r\) power
sums as the corresponding row of \(W\), and that
\(\widetilde W_{ij}\ge h>0\) everywhere.
If \(r\ge C\log^2(2d)\), whenever \(W_{ij}\le h/2\)
one has
\[
         (WW^{\mathsf T}W)_{ij}
                    \ge c\, h^3 \frac{r^8}{\log^6(2d)}
\]
for absolute constants \(C,c>0\).
There is no upper entry bound assumed on
\(\widetilde W\).
\end{theorem}

\subsection{Distinguishing the two ends of a spectrum}
\begin{lemma}\label{lem:raw-twoends}
Let \((x_j),(y_j)\) be real lists of length \(d\)
with equal power sums through order
\(r\ge C\log^2(2d)\), where
\(-1\le x_j\le1\), \(\max_j x_j\ge1-\delta/2\),
and \(\max_j y_j\le1-\delta\) for \(0<\delta\le1\).
Then
\[
   \delta\le C_1\frac{\log^2(2d)}{r^2},\qquad
   D_0=\sum_j(1-x_j^2)^2
        \ge c_1\,\frac{\delta^2 r^5}{\log^4(2d)} .
\]
\end{lemma}

\begin{proof}
The largest elements differ, so \(r<d\) by Newton's
identities. The largest even moment at order at most
\(r\) bounds \(\max_j |y_j|\) by
\(d^{1/(r-1)}\le2\). With \(k=\lfloor r/16\rfloor\),
apply the nonnegative test
\[
       T_k\left(1+\frac{2(t-1+\delta)}{3-\delta}\right)^2.
\]
Its values on the \(y_j\) are at most one, so its value
at \(x_*=\max_j x_j\) is at most \(d\).
The hyperbolic cosine formula proves the first claim
and in particular \(r\delta=O(1)\).

The fourth moments give \(D_0=\sum_j(1-y_j^2)^2\).
Set \(u=\max\{2\delta,4\sqrt{D_0/r}\}\).
If \(u\ge1/8\), the first bound and a sufficiently
large choice of \(C\) imply \(D_0\ge c_2r\), giving
the desired estimate at once. Assume \(u<1/8\).
Call an entry \(y_j\) \emph{exceptional} if \(|1-y_j^2|>u\).
There are at most \(D_0/u^2\le r/16\) exceptional entries. An
entry that is not exceptional has
\(\sqrt{1-u}\le|y_j|\le\sqrt{1+u}\), so it lies in
\[
      [-1-u,-1+u]\ \cup\ [\sqrt{1-u},\,1-\delta] .
\]
For these entries \(e\) form the product
\[
              A(t)=\prod_{e}\frac{t-e}{x_*-e}.
\]
Every exceptional entry satisfies \(e<\sqrt{1-u}\le1-u/2\),
since \(e\le1-\delta\), while \(x_*\ge1-u/4\). Hence
\(0\le A\le1\) on \([\sqrt{1-u},1-\delta]\), and \(|A|\le (9/u)^k\) on
\([-1-u,-1+u]\).
Apply the squared test
\[
     \left[
        A(t)\left(\frac{1+t}{2}\right)^{6k}
          T_k\left(1+\frac{2(t-1+\delta)}{u-\delta}\right)
      \right]^2 .
\]
Its degree is at most \(16k\le r\), it is at most one at the
positive entries that are not exceptional, and it vanishes at
the exceptional entries. On the negative interval the Chebyshev factor
has modulus at most \((20/u)^k\), by \(u-\delta\ge u/2\)
and the elementary bound
\(|T_k(z)|\le\max(1,2|z|)^k\) on the real line.
Thus the whole test is bounded there by
\([(9/u)(20/u)(u/2)^6]^{2k}\le1\).

At \(x_*\), \(A=1\) and the middle factor stays
bounded below by a positive absolute constant because
\(r\delta=O(1)\). Comparing the sums yields
\[
           \cosh^2(c_3 k\sqrt{\delta/u})\le C_2 d .
\]

Thus \(\delta/u\le C_3\log^2(2d)/r^2<1/2\)
by the hypothesis on \(r\). Consequently \(u\)
must equal \(4\sqrt{D_0/r}\), proving the second claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:raw-barrier}]
Write \(W_{ij}=A(1-T_{ij})\); then \(|T_{ij}|\le1\)
and the row and column sums of \(T\) vanish.
Set \(\delta=h/A\le1\), by the first moments.
For the fixed row \(i\), the lists \(x_z=T_{iz}\)
and \(y_z=1-\widetilde W_{iz}/A\) meet the assumptions
of Lemma~\ref{lem:raw-twoends}, by expansion and
\(W_{ij}\le h/2\). In particular \(d>r\).
Zero row and column sums give
\begin{align*}
 (WW^{\mathsf T}W)_{ij}
    &=A^3\sum_{z,k}(1-T_{iz}T_{kz}T_{kj})\\
    &\ge A^3d\sum_z(1-|T_{iz}|)
        \ge A^3d D_0/4 .
\end{align*}
Use the two bounds of the lemma in succession to get
\[
    A^3 d D_0\ge c_2 h^3
              \frac{d r^5}{\delta\log^4(2d)}
          \ge c_3 h^3\,\frac{r^8}{\log^6(2d)} .
\]
This proves the result.
\end{proof}

\begin{remark}[Consequence for designs with one table of links]
We sketch why Theorem~\ref{th:raw-barrier} limits such designs;
the details are not needed elsewhere. Consider a chain built as in Section~\ref{sec:gates} but without
private paths, in which the block of low-weight links between the
two families of a partnership is
$W+q_\ell(z)\mathbf1\mathbf1^{\mathsf T}/n$ for a table $W$ of
label weights, independent of the addresses, to which
Theorem~\ref{th:raw-barrier} applies with $h=1/n$, the table
$\widetilde W$ being that of a second model in which every pair of
labels is joined with normalized weight at least one. Suppose
$r\ge c\,n^{1/4}\log^{3/4}n$. A pair of labels with
$W_{ij}<1/(2n)$ is then joined by trajectories that cross the
table three times, through two intermediate roots, and by the
theorem their total normalized weight
$n(WW^{\mathsf T}W)_{ij}\ge c'r^8/(n^2\log^6(2d))$ is bounded away
from zero. Inserting this into the crossing sums of
Lemma~\ref{lem:crossing}, with $t-2$ in place of $t$, shows that
the separation distance at $\lfloor ca\rfloor$ tends to zero for
every $c>1$, whatever the templates. Such a design therefore has
separation cutoff at $a$ and cannot realise other profiles once
$r$ exceeds $n^{1/4}\log^{3/4}n$ by a constant factor. The private
paths of Section~\ref{sec:gates} avoid this because a second
traversal costs a further time $a$.
\end{remark}

\section{Additive errors in the coincidence moments}
\label{sec:abs-main}

We now allow the mixed coincidence moments~\eqref{eq:mixed} of two
chains $P,Q$ on the same $N$ states to differ slightly. Impose
\begin{equation}\label{eq:abs-tol}
      |M_x(P;t_1,\ldots,t_j)-M_x(Q;t_1,\ldots,t_j)|
                       \le\epsilon_N
      \qquad(1\le j\le r_N)
\end{equation}
for every $x$ and all nonnegative integer times. The
order cap $r_N$ may be infinite. The tolerance is an
absolute probability error. Put
\[
 R_N=(N\log^2(2N))^{1/3},\qquad
 E_N=\log(1/\epsilon_N),\qquad
 k_N=\min\{r_N,E_N/\log(2N)\}.
\]
We allow $0\le\epsilon_N\le1$ and use $E_N=\infty$
for zero error.

\begin{theorem}\label{thm:abs}
The following are exact sequence criteria.
\begin{enumerate}
\item Families as in Theorem~\ref{th:gates}, in which exact
matching of mixed moments is replaced by the
tolerance~\eqref{eq:abs-tol} between any two members, exist for
all sufficiently large $N$ if and only if $k_N=o(R_N)$.
\item Universal transfer of separation cutoff,
including its asymptotic location, holds if and
only if $\liminf k_N/R_N>0$.
\item Universal convergence to zero of
$\sup_{t\ge0}|s_P(t)-s_Q(t)|$ holds if and only if
$k_N/R_N\to\infty$.
\end{enumerate}
In particular with all orders available the critical
logarithm of the reciprocal precision is
$\Theta(R_N\log(2N))$. For all upper implications
it suffices to test the repeated-time moments alone.
No equal-spectrum hypothesis or TV assumption is needed.
The examples for the converse implications satisfy the
tolerance for all lists of times. The
profile families are those of Theorem~\ref{th:gates}, with
their common return and report laws and their common worst
total variation, relative entropy and centred norm curves.
\end{theorem}

In the first assertion the family is chosen before the
nonincreasing function $\phi:(1,2)\to[0,1]$.
A model at each order can then be selected to give
separation limit $\phi(c)$ at $\lfloor ca_N\rfloor$,
including the chosen values at jumps. Before $a_N$
in the limiting scale the limit is one and after
$2a_N$ it is zero. All model sequences have TV cutoff
at the common diverging scale $a_N$. Tolerances are
pairwise across the family. The errors are deterministic and
worst-case; this is not a statistical model.

\subsection{Robust deletion and the time comparison}

\begin{lemma}\label{lem:abs-test}
Let $p,q$ be probability vectors on $N$ points with
$\alpha=\min p<\min q=\beta$. Suppose the discrepancies
of their ordinary power sums through degree $\nu$ are at
most $\epsilon$. Let $2/N\le u\le1$ and suppose at most
$\nu/8$ entries of $q$ exceed $u$. If $\nu\ge 8$ and
$\epsilon(40/u)^\nu\le N$, then
\[
                  N(\beta-\alpha)
               \le C Nu\,\frac{\log^2(2N)}{\nu^2}.
\]
\end{lemma}
\begin{proof}
Set $l=\lfloor \nu/4\rfloor$. Use the nonnegative
polynomial
\[
 A(z)=\prod_{q_i>u}\frac{q_i-z}{q_i-\alpha},\qquad
 B(z)=A(z)^2
   T_l\!\left(1+\frac{2(\beta-z)}{u-\beta}\right)^2 .
\]
The degree of $B$ is at most $\nu$. Use the absolute
coefficient sum as a submultiplicative norm.
Each factor of $A$ has norm at most $4/u$, and
the affine argument of $T_l$ has norm at most $7/u$.
By the Chebyshev recurrence the composed polynomial
has norm at most $(21/u)^l$. Thus
$\|B\|_{\rm coeff}\le(40/u)^\nu$. On entries of $q$
the test is bounded by one, using its zeros above
$u$. Its constant term cancels in comparing sums.
Therefore
\[
 \cosh^2\left(l\,\operatorname{arcosh}
         (1+2(\beta-\alpha)/(u-\beta))\right)
 \le \sum_i B(p_i)\le N+\epsilon(40/u)^\nu\le 2N .
\]
Since $0<2(\beta-\alpha)/(u-\beta)\le2$, the
inverse hyperbolic cosine on the left is bounded
below by $c\sqrt{(\beta-\alpha)/u}$. This proves
the assertion.
\end{proof}

\paragraph{Comparing the relaxation times.}
The spectrum need not be assumed equal. Put
$\lambda_P,\lambda_Q$ for the second eigenvalues
and $\tau_P,\tau_Q$ for the relaxation times.
For $N\ge4$ both second eigenvalues lie in $[1/3,1)$
by the trace bound from half-laziness. The second
moments give at every integer $t$
\[
      |\operatorname{tr}P^{2t}-\operatorname{tr}Q^{2t}|
                                    \le N\epsilon_N .
\]
If $E_N/\log(2N)\to\infty$ and $r_N\ge2$, then
\[
             \tau_Q/\tau_P=1+O(\log(2N)/E_N).
\]
For zero error this follows by letting $t\to\infty$
in the trace comparison after subtracting the unit
eigenvalue. Otherwise take
$t=\lfloor E_N/(4|\log\lambda_P|)\rfloor$.
Then
$\lambda_Q^{2t}\le N\lambda_P^{2t}+N e^{-E_N}
 \le 2N\lambda_P^{2t}$.
Taking logarithms and reversing the comparison
bounds the ratio of the two logarithmic decay rates.
Concavity of $1-e^{-z}$ transfers this to the gaps.

\paragraph{Uniform errors at a fixed observation time.}
When $k_N$ diverges, take
$\nu=\min(\lfloor N/4\rfloor,\lfloor k_N/4\rfloor)$.
For large $N$ this degree satisfies the noise condition
of Lemma~\ref{lem:abs-test} at $u=8/\nu$. The count
assumption is automatic by unit mass. Hence
\[
 \sup_t |s_P(t)-s_Q(t)|
  \le \min\{1,\ C N\log^2(2N)/\min(k_N,N)^3\}.
\]
This proves the sufficient direction in part 3.

\paragraph{The critical shift.}
Assume $k_N\ge c_0 R_N$ and fix $\eta>0$.
Use $\nu=\lfloor c_0 R_N/4\rfloor$ and $u=\delta/\nu$
with a sufficiently small fixed $\delta>0$ depending
on $c_0,\eta$. The noise condition holds since
$\nu\log(40\nu/\delta)\le E_N$ for all large $N$.
If $N(\beta-\alpha)>\eta$, the lemma implies
that more than $\nu/8$ entries of $q$ exceed $u$.
At most $\nu/32$ exceed $32/\nu$. Thus the band
$(u,32/\nu]$ carries mass at least $b=\delta/16$.

Follow the same row of $Q^t$ over time. Let $A_t$
be its probability on entries above $u$, and $B_t$
its probability on entries above $32/\nu$. For
$v=\lceil C_1\tau_Q\rceil$,
\[
         A_{t+v}\le B_t+\frac{\nu}{\delta N}
                            + e^{-C_1}\sqrt{32/\delta}.
\]
Indeed the part above $32/\nu$ contributes at most
$B_t$. The other part has centred counting norm
at most $\sqrt{32/\nu}$ in $\ell^2$ and the next
target set has cardinality at most $\nu/\delta$.
Spectral contraction proves the display. Choose
$C_1$ and then $N$ large so that the last two
terms sum to at most $b/2$. When the band has
mass at least $b$ this gives $A_{t+v}\le A_t-b/2$.

Take $l=\lceil 3/b\rceil$. If
$s_P(t+lv)>s_Q(t)+\eta$, choose a row minimizing
the $P$ entry at time $t+lv$. Each row minimum
is nondecreasing under a doubly stochastic evolution.
At every intervening time the paired row minima
therefore have gap greater than $\eta/N$ in the
required direction. The previous display would
force $l$ decreases by at least $b/2$, impossible.
Interchange the two chains to obtain
\[
       s_P(t+\lceil C_\eta\tau_P\rceil)
                         \le s_Q(t)+\eta,\qquad
       s_Q(t+\lceil C_\eta\tau_P\rceil)
                         \le s_P(t)+\eta
\]
using the relaxation comparison. At a separation
cutoff of diverging location $T$,
$\tau_P,\tau_Q=o(T)$ by the eigenfunction bound
and the comparison. Thus cutoff transfers by
taking fixed relative shifts and sending $\eta$
to zero. This proves sufficiency in part 2.
In particular the two profiles identically zero
and one on $(1,2)$ cannot both occur along any
subsequence with $k_N\gtrsim R_N$, proving necessity
in part 1.

\subsection{A bound beyond the matched orders}
\label{sec:raw-tail}

\begin{lemma}\label{lem:o2b-tail}
Use the construction of Section~\ref{sec:gates} with matched order
$k$ sufficiently large and label count $d\asymp k$. There is an
absolute $C$ such that, simultaneously for all pairs of models
$P,Q$, all starts, all orders $j$ and all time lists
$\mathbf t=(t_1,\ldots,t_j)$,
\[
 |M_x(P;\mathbf t)-M_x(Q;\mathbf t)|
 \le
 \begin{cases}
 0,& j\le k,\\
 (C/d)^{j-1},& j>k.
 \end{cases}
\]
In particular no union bound over observation times
or over the number of models occurs.
\end{lemma}

\begin{proof}
By the two invariant spaces of Section~\ref{sec:gate-moments}, for
a fixed start the only possible differences occur at destinations
in the partner family, including its private paths.
This holds also for a start on a private path. For a fixed ordinary
destination address the row on the $d$ labels lies in the span of
$1,v$. At a fixed path address and level its restriction
over labels and path indices lies in the span of
\[
                  \mathbf1,\ e,\ p_i,\ d_*,\ v_i p_i ,
\]
in the notation of Section~\ref{sec:gate-moments}. Use the
orthogonal basis
\[
   \mathbf1,\quad e-\mathbf1/2,\quad
   p_i-\mathbf1/2,\quad d_*,\quad v_i p_i-d_*/4 .
\]
Indeed the even and odd spaces are orthogonal, and
$\langle p_i,e\rangle=1$, $\|p_i\|^2=3/2$ on each
individual label. The squared norms in counting
measure on the entire fibre are respectively
$4d,d,d/2,2d,5d/8$. For the ordinary basis the
squared norms are $d,d/2$. Since the basis entries
are bounded, the orthogonal projection matrix onto
either span has entries bounded by $C/d$.
Applied to a nonnegative row of mass at most one
this shows that every entry of a row of a power of $P$ or $Q$ at
a destination in the partner family is at most $C/d$.

Each of the two sums of products restricted to the partner family
is nonnegative, and it is at most $(C/d)^{j-1}$ by using
one factor for the row mass. Their absolute difference
obeys the same bound. The lower orders agree exactly
by Section~\ref{sec:gate-moments}.
\end{proof}

\subsection{Sharpness at every precision}
\label{sec:abs-lower}

\begin{proof}[Completion of Theorem~\ref{thm:abs}]
First suppose $k_N=o(R_N)$. In Lemma~\ref{lem:o2b-tail}
use the exact matched order
\[
           k=\left\lceil\max\{N^{1/4},8k_N\}\right\rceil .
\]
This is $o(R_N)$ and the family of Theorem~\ref{th:gates} exists
on every sufficiently large $N$. When $r_N\le k$ all
requested moments match exactly. Otherwise
$k_N=E_N/\log(2N)$, and for all $j>k$ the bound
on the error is
\[
           (C/d)^{j-1}
             \le \exp[-(k/5)\log N]
             \le e^{-E_N}
\]
for large $N$, using $d\asymp k\ge N^{1/4}$.
This proves the first part, including all time lists
even at arbitrarily high orders.

If $\liminf k_N/R_N=0$ take a subsequence with
ratio tending to zero. Select there the profiles
identically zero and $1/2$ respectively. The first
chain has separation cutoff. The other has none at any
location, since its separation distance stays near $1/2$
throughout the interval between $a_N$ and $2a_N$. For the other
values of $N$ pad with two identical cutoff examples
at a fixed small matched order. Their data agree
automatically at every order, and the full first
sequence retains separation cutoff. This proves the
remaining direction of part 2.

For part 3 take any subsequence with $k_N=O(R_N)$
and use the same choice of $k$, now with the static
two-list examples of Theorem~\ref{th:raw-sharp}. Here $k\le N/8$
eventually. In the notation of those examples the
only varying block has entries $a_t\pm b_t v_i v_j$
on $d$ destinations, with $\sum_j v_j=0$,
$\max_j |v_j|=1$. Its row mass is $d a_t\le 1$.
Nonnegativity in both models gives
$|b_t v_i|\le a_t$ by the positive endpoint $v_j=1$.
Every varying entry is therefore at most $2/d$.
The same tail argument shows that even the full
mixed-time discrepancies above $k$ meet the required
precision. The gap at time one is at least
$c\min(1,N\log^2(2N)/k^3)$, bounded away from zero
on this subsequence. As before, for the other values of $N$ one
may use identical chains. This proves part 3.
\end{proof}

\section{Beyond uniform stationarity}
\label{sec:weighted}
The following transfer concerns the entire class of finite
reversible half-lazy chains at a prescribed smallest stationary
mass. It is not a sharpness assertion for every prescribed
stationary vector. Fix a strictly positive law $\pi$ on the state space, stationary
and reversing for all the chains compared, and put
\[
 B=1/\min_x\pi(x),\qquad
 R(B)=(B\log^2(2B))^{1/3},\qquad
 f_t(x,y)=P^t(x,y)/\pi(y).
\]
Use separation $1-\min_{x,y}f_t(x,y)$ and the measurements
\begin{equation}\label{eq:weighted}
       \sum_y\pi(y)\prod_{i=1}^j f_{t_i}(x,y) .
\end{equation}
These are stationary-density moments. They weight a
coincidence at $y$ by $\pi(y)^{1-j}$. For the uniform law
this just rescales the raw moments by a known constant.

\begin{theorem}\label{th:weighted}
Consider irreducible half-lazy chains that are reversible with
respect to a common strictly positive law $\pi$, and let $B$ and
$R(B)$ be as above.
\begin{enumerate}
\item Suppose two such chains have equal density
moments~\eqref{eq:weighted} with $t_1=\cdots=t_j$, for
$1\le j\le r$, at every start and every time, where $r\ge2$. Then
they have the same relaxation time $\tau$. If moreover
$r\ge c_0R(B)$, then for every $\eta>0$ and all sufficiently large
$B$ their separation curves satisfy~\eqref{eq:shift-crit} with
$C=C(c_0,\eta)$. Consequently, along sequences with
$\liminf r_k/R(B_k)>0$, separation cutoff transfers at the same
location.
\item Let $B_k\ge2$ be real numbers tending to infinity and let
$r_k\ge1$ be integers. If separation cutoff transfers, at the same
location, between any two sequences of such chains with
$1/\min\pi=B_k$ that match all the moments~\eqref{eq:weighted} and
all the raw mixed moments~\eqref{eq:mixed} through order $r_k$,
then $\liminf r_k/R(B_k)>0$.
\item With $B_k$ and $r_k$ as in~(2), there exist families of such
chains with $1/\min\pi=B_k$ that match all these moments, all
return probabilities and the worst-start TV curve, have TV cutoff
at a common time and realize every nonincreasing separation profile
on $(1,2)$, if and only if $r_k/R(B_k)\to0$.
\end{enumerate}
The stationary laws in~(2) and~(3) are constructed in the proof.
The statements are not claimed for every prescribed $\pi$.
\end{theorem}
\begin{proof}
For the upper bound use the smaller of the prescribed order
and $\lceil c_0 R(B)\rceil$ for a fixed positive $c_0$
below its asymptotic lower multiple. Denote the resulting
order by $r$. The second moment at $x$ gives
$P^{2t}(x,x)/\pi(x)$ by reversibility. Summing the recovered
diagonals gives equal spectra, as before.

For a row of density $q$ whose minimum exceeds the paired
minimum of density $p$ by more than $\eta$, put
$u=\delta B/r$ with $\delta$ small and fixed.
If there are at most $r/8$ atoms with $q>u$, use the
same squared polynomial test as in the proof of
Theorem~\ref{th:critshift}. Divide the bound on its
expectation under $\pi$ by the weight of an atom
achieving the minimum of $p$. The resulting bound on
the test's value at that minimum is at most $B$.
This yields a gap at most
$C u\log^2(2B)/r^2$, a contradiction for sufficiently
small $\delta$. Thus at least $r/8$ atoms exceed $u$
and at most $r/32$ exceed $32B/r$, by the minimum mass
bound. The intermediate band has probability at least
$\delta/16$ under $q\,d\pi$. The part below $32B/r$
has centred stationary $L^2$ norm at most $\sqrt{32B/r}$.
At the next sampled time the high set has stationary mass
at most $r/(\delta B)$. Spectral smoothing now gives the
same error
$r/(\delta B)+e^{-C_2}\sqrt{32/\delta}$.
The row minimum of density is nondecreasing by stationarity.
The rest of the threshold proof applies verbatim.

For the lower bounds start on $n=\lfloor B/2\rfloor$
uniform states. Use Theorem~\ref{th:gates}, since $R_n$
and $R(B)$ are comparable. Pick one terminal point $z$
and split it into two states of masses $1/B$ and
$1/n-1/B$, both at least $1/B$. Leave all other points
unchanged. Let $\mu_x$ be the conditional stationary law
on the new points representing $x$.
Write $\lambda_T$ for the terminal contrast eigenvalue.
This is common to all models and lies in $[1/2,1)$:
the terminal restriction is a scalar matrix plus a
nonnegative multiple of uniform averaging, with the
scalar tending to $1-1/8$.
For representatives $x',y'$ of $x,y$ define
\[
 \widetilde P(x',y')=\lambda_T{\bf1}_{x'=y'}
       +\big(P(x,y)-\lambda_T{\bf1}_{x=y}\big)\mu_y(y').
\]
Unsplit diagonals retain their old values. The only
new off-diagonal positivity check uses $P(z,z)\ge\lambda_T$.
The kernel is reversible, half-lazy and irreducible.
By decomposition into functions constant on each fibre and
the remaining contrast, its powers use the same formula
with $P^t$ and $\lambda_T^t$.

For a start outside the split point the terminal contribution
to every mixed moment is common, and all varying entries
still have uniform mass $1/n$. Rows from the split states
are common. Thus all moment and corresponding return
identities persist. The report of Section~\ref{sec:gates} can give
the new name at a split point: conditional on a visit
from outside, the choice has law $\mu_z$, and the
within-fibre transition is common. Every visit to $z$
was already disclosed. Separation is unchanged, since
the distinct new representatives have the same transition
density to each other as two different original terminal
points. A new diagonal entry cannot lower the minimum.
For starts outside $z$ all density distances remain
unchanged. The two new rows cannot spoil TV cutoff since
their additional TV discrepancy at step $t$ is at most
$\lambda_T^t$. They are common, and all previous maxima
have an unchanged representative since another terminal
point can represent the old row of $z$. This proves all
claims, including the identical-pair padding in the proof
of Corollary~\ref{cor:trichotomy}.
\end{proof}

\section{Formal verification}
\label{sec:formal}
The main statements of this paper have been formalized and proved in
Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib} (Lean v4.37.0, Mathlib
v4.37.0). The sources are distributed with the paper in the ancillary
folder \texttt{anc/lean}. They consist of 86 modules. They build from
source without warnings, they contain no \texttt{sorry} and declare no
axioms, and the audit file \texttt{Audit.lean} reports that each of the
46 entry theorems depends only on the three standard axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
A machine-checked proof certifies that the formal statement follows
from the axioms. It does not certify that the formal statement says
what the paper says, nor that the result is new. We therefore record
exactly which statements were formalized.

\subsection{Definitions}
The formal definitions are elementary and can be read independently
of the proofs. A chain is a real $N\times N$ matrix that is row
stochastic, symmetric, has diagonal entries at least $1/2$ and has a
positive entry in some power between any two states
(\texttt{B370.IsSymHalfLazyChain}). Separation is
$1-N\min_{x,y}P^t(x,y)$ (\texttt{B370.sepDist}), cutoff is the
two-sided window definition of Section~\ref{sec:setting}
(\texttt{B370.HasCutoffAt}), and $R_N$ is \texttt{B373.critR}.
Matching of row moments and of mixed moments are
\texttt{B373.RowMomentsAgree} and \texttt{B373L.MixedAgree}. The
second eigenvalue is defined as the operator norm on mean-zero
vectors (\texttt{B373.secondEig}); that this is $\lambda_2$ for a
chain is standard but is not itself stated in Lean.

\subsection{What is formalized}
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
Statement in this paper & Lean theorem & Remarks\\
\midrule
Theorem~\ref{th:raw-minimum} & \texttt{B373.stage1} & complete\\
Corollary~\ref{cor:raw-upper}, single time & \texttt{B373.stage1Cor} &
   the consequences for all times have no separate statement\\
Proposition~\ref{pr:raw-relative}, inequality & \texttt{B373.stage2} &
   as above\\
Theorem~\ref{th:critshift}, the two shifts & \texttt{B373.stage3} &
   complete\\
Theorem~\ref{th:critshift}, cutoff transfer & \texttt{B373.stage4} &
   one direction; the other follows by exchanging the chains\\
Lemma~\ref{lem:raw-end}, Lemma~\ref{lem:raw-four} &
   \texttt{B373L.rawEnd}, \texttt{rawFour'} & complete\\
Theorem~\ref{th:gates} & \texttt{B373L.gatesTheorem} &
   the full equivalence\\
Scale $a_N$ in Theorem~\ref{th:gates} & \texttt{B373L.sufficiency} &
   absolute constants\\
Corollary~\ref{cor:trichotomy}(1) & \texttt{B373L.gatesTheorem} & \\
Corollary~\ref{cor:trichotomy}(2) & \texttt{B373.stage4}, \texttt{B373L.\allowbreak trichotomyLower'} & two implications, proved
   separately\\
Theorem~\ref{thm:abs} & \texttt{O201.o201Full} & the three criteria;
   see below\\
Theorem~\ref{th:weighted} & \texttt{B374.b374Weighted} & threshold
   statements only; see below\\
\bottomrule
\end{tabular}
\end{center}

\subsection{What is not formalized}
The following parts of the paper rest on the written proofs alone.
\begin{itemize}
\item Theorem~\ref{th:raw-tv}, on total variation.
\item Theorem~\ref{th:raw-sharp} in the stated generality. The
static two-list examples are formalized in the range used by
Theorem~\ref{thm:abs} (\texttt{O201.lowerStatic}), without the
assertion on diagonal blocks and for orders at least $N^{1/4}$.
\item Lemma~\ref{lem:raw-twoends} and Theorem~\ref{th:raw-barrier},
which are not used in the proofs of the main theorems.
\item In Theorem~\ref{thm:abs}: the statement that the profile
families keep common return and report laws, and the comparison of
relaxation times beyond the inequality used in the proof.
\item In Theorem~\ref{th:weighted}: the equality of the relative
entropy and $L^p$ curves and the reports for the lower-bound
families. The stationary laws in the lower bounds are constructed,
not prescribed, and the scale $a$ is only shown to exist.
\item The optimality remark after Lemma~\ref{lem:raw-four} and the
finite checks of Section~\ref{sec:finite}.
\end{itemize}

\subsection{Differences between the formal and the written proofs}
The formal statements were fixed before the proofs were written, and
no hypothesis was added afterwards. In the formal statement the
comparison constants in the scale $a_N$ are absolute, chosen before
the sequence $r_N$. The formal proof of sufficiency in
Theorem~\ref{th:gates} follows the construction of
Section~\ref{sec:gates} with the same parameters, but takes
different routes for three estimates: total variation cutoff and the
separation limits outside the window are obtained without the
first-and-last-visit decomposition; the decay of the tree walk uses
an entrywise geometric bound with ratio $49/50$ in place of
Lemma~\ref{lem:tree-radius}; and drift and survival are controlled
by exponential moments. The statements are unaffected.

\subsection{Checks of the formalization}
The fixed statements were compared with the manuscript before the
proofs were written, and the completed developments were compared
with the fixed statements afterwards. These comparisons were made by
AI systems other than those that wrote the proofs. They are not a
substitute for review by human experts, which this paper has not yet
had. For the present distribution all 86 modules were rebuilt from
source in one package against a cached build of Mathlib; we did not
rebuild Mathlib itself.

\subsection{Finite checks}
\label{sec:finite}

The algebraic identities of Section~\ref{sec:gate-moments} and the
lengths of the paths were also checked in exact arithmetic on small
instances. The accompanying script \texttt{anc/four\_exact.py}, whose
output is recorded in \texttt{anc/four\_exact.log}, uses a single
partnership with
labels
\((v_i,w_i)=(\cos(2\pi i/q),\sin(2\pi i/q))\)
for \(0\le i<q\). We keep the ordinary tree, the four
private paths of length \(s=4m\), their compensation,
the extra tree, the terminal states and the additional
point. To test the mechanism at finite sizes use
\[
       |T|=1024qb,\qquad \epsilon=\alpha=1/128,\qquad
         g=1/(32qb),\qquad \beta=10^{-5}.
\]
The template is constant \(1/2\), so at these depths
the low-weight partner entries equal \(1/(16hn)\)
when the remaining depths sum to \(h\). This is a
finite test of the algebra and the path lengths. The
chosen finite parameters do not test asymptotic rates.

\begin{center}
\begin{tabular}{rrrrrr}
\(m\)&\(q\)&\(N\)&compressed size&common entries&mixed sums\\
\hline
1&5&5292&174&9078&714\\
1&7&7408&242&12546&714\\
2&7&22894&1392&26562&68
\end{tabular}
\end{center}

Keep one terminal name and aggregate the remaining names
using permutation symmetry. A separate start in the
marked name covers every terminal start by relabelling.
Clear a common denominator and compute in the rational
basis of powers \(1,z,\ldots,z^{q-2}\), where
\(z=2\cos(\pi/(2q))\). The monic polynomials used for
reduction are \(z^4-5z^2+5\) and
\(z^6-7z^4+14z^2-7\). They vanish by the multiple-angle
formula, and are irreducible by Eisenstein at \(q\).

The script verifies detailed balance with multiplicities,
holding, compensation and the following certificate.
For each ordinary address or path level it checks
orthogonality of the two displayed local spaces. Every
nonpartner block is common and maps the local even
and odd spaces into the corresponding spaces. In both
orientations of every partner block, the sum of the two
matrices has columns in the even space, their difference
has columns in the odd space. Thus the conjugacy and
principal-block identities hold at all powers. The same
check retains the terminal coordinates, and the means of
the even columns on the two active end indices agree,
as required for the common report.

For every multiset of one to three local basis functions
with an odd number of odd functions, the program verifies
that the product sums to zero over the destination fibre.
There are four such checks on ordinary labels and 24 on
a path level in each example. By multilinearity this
certifies all mixed times through order three for every
start, including points internal to a path, even in the
pentagon case where the general degree estimate alone
would give only two orders.

Independently the last two columns of the table count
direct comparisons by row multiplication. These include
ordinary and internal starts, and all multisets of one
to three times from \(\{0,1,4,8,9,10,16\}\) at depth
one or \(\{1,8,17,18\}\) at depth two. The fourth
ordinary row power sum at time \(2s+2\) differs at the
root of label zero in every example.
Finally remove the terminal region, the additional point,
all low-weight links and all refreshes. Breadth-first
search checks the \(515\) opposite-family ordinary pairs
in total. With straight end matching every distance is
\(2s+1=a+1\). With the swap, exactly the pairs having
label zero at both ends have distance \(4s+3=2a+3\);
the other distances are unchanged.

These checks concern finite instances with parameters chosen for
the purpose. They test the algebra and the lengths of the paths,
not the asymptotic estimates.

\section{Open problems}
\label{sec:open}
\begin{enumerate}
\item \emph{Approximate matching.} Theorem~\ref{thm:abs} treats a
worst-case additive error. What is the threshold when the moments
are estimated from independent samples, so that the error at order
$j$ is random and decreases with the number of samples?
\item \emph{Total variation.} Theorem~\ref{th:raw-tv} shows that
order $N^{1/3}$ suffices to synchronize total variation cutoff. We
do not know whether this order is necessary. The families of
Theorem~\ref{th:gates} cannot decide this, since their total
variation curves coincide.
\item \emph{Natural chains.} The chains of Section~\ref{sec:gates}
are designed for the purpose, have transition probabilities that
are real numbers of very different sizes, and exist only for large
$N$. Do random walks on graphs of bounded degree, or on groups,
exhibit the same threshold? Is the critical order smaller within
such a class?
\item \emph{Prescribed stationary laws.} In
Theorem~\ref{th:weighted} the stationary law of the lower-bound
examples is constructed. Is the threshold $(B\log^2(2B))^{1/3}$
sharp for every prescribed stationary law with smallest mass $1/B$?
\item \emph{The window.} At the critical order,
Theorem~\ref{th:critshift} compares separation curves up to a shift
of a bounded number of relaxation times. Is a shift of this size
necessary when $r\asymp R_N$?
\item \emph{Intermediate list lengths.} Lemma~\ref{lem:raw-end}
gives the order of the largest possible gap between the maxima of
two lists of length $r+O(\sqrt r)$ with equal power sums through
order $r$. Determining the exact extremal gap for every pair of
length and order would interpolate between that lemma,
\cite{Hex02971} and \cite{AOSS}.
\end{enumerate}

\section*{Statement on the use of artificial intelligence}
This research was carried out with extensive assistance from
artificial-intelligence systems, principally OpenAI Codex. Most of
the conjectures and of the mathematical proofs were generated by
artificial-intelligence systems. The human author chose the initial
research goals, took part in a number of research decisions, and
provided intuitive suggestions during the course of the work. In
addition, the first draft of this manuscript and the Lean
formalization were produced by artificial-intelligence systems
(Antigravity and Claude).

\end{document}